\documentclass[11pt,twoside]{scrartcl}

\usepackage{dnmath}

\usepackage{amscd}
\usepackage{latexsym}
\usepackage{tikz}
\usetikzlibrary{cd}

\tikzset{
  fr strand/.style={line width=.55pt,line cap=round,line join=round},
  fr bundle/.style={fr strand,line width=1.45pt},
  fr box/.style={draw,fill=white,line width=.5pt},
  fr vertex/.style={circle,fill,inner sep=1.15pt,outer sep=0pt},
  fr label/.style={font=\scriptsize,inner sep=1pt}
}
\newcommand{\frdiagram}[1]{%
  \begin{tikzpicture}[baseline={(current bounding box.center)}]
    #1
  \end{tikzpicture}}

\theoremstyle{dnplain}

\theoremstyle{dndefinition}

\theoremstyle{dnremark}

\title{Finite reconstruction of braided fusion categories and braiding reversal for \texorpdfstring{$F_4$}{F4} at level 4}
\author{Dmitri Nikshych}
\date{}
\dnshorttitle{Finite reconstruction and braiding reversal}
\dnshortauthor{D. Nikshych}
\dnaffiliation{Department of Mathematics and Statistics,\\
University of New Hampshire, Durham, NH 03824, USA}
\dnemail{dmitri.nikshych@unh.edu}

\newcommand{\ContributorStatement}{%
  \hrule height .55pt
  \vspace{5pt}%
  {\small\noindent\textbf{Contributor's statement.}
In my earlier note~\cite{F4Orbifold} I mentioned that I was looking
for a purely categorical proof of braid reversal for $\mathcal C(F_4,4)$.
ChatGPT produced a first version of such a proof, which underwent
substantial changes in the course of our discussions. The theory of
two-sided towers of endomorphism algebras grew out of our efforts
to deduce a braided equivalence from calculations involving only
the first few tensor powers of a generator. I am particularly
pleased with the results on braid generation that emerged from
these discussions. I have checked and understand the arguments
in the present version, although I cannot claim to have independently
verified every computational detail. I am now revising this draft
to bring the exposition closer to my own mathematical taste and style.
I intend to post the resulting paper on the arXiv and submit it for
publication.
  \par}%
  \vspace{5pt}%
  \hrule height .55pt
  \vspace{1.6em}%
}

\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}
  {\small\noindent\dnmath@metadatalabel{Abstract.}\enspace\@abstract\par}
  {\ContributorStatement%
   {\centering\textsc{Abstract}\par}%
   \medskip
   \small
   \setlength{\parindent}{1.5em}%
   \setlength{\parskip}{0pt}%
   \noindent\@abstract\par}
  {}{\PackageError{paper}{Could not patch title page}{}}
\makeatother

\begin{document}
\raggedbottom
\begin{abstract}
We give finite criteria for reconstructing braided fusion categories
from the endomorphism algebras of tensor powers of a simple generator.
Let $X$ be a simple self-dual object of a braided fusion category
$\mathcal{C}$ such that every simple object of $\mathcal{C}$ occurs
in $X^r$. We show that the two-sided tower of algebras
$\operatorname{End}(X^n)$ through degree $r+2$, together with the
braiding $c_{X,X}$ and the projection onto the unit summand of $X^2$,
determines $\mathcal{C}$ up to braided equivalence.

For generators with unique quadratic and cubic invariants we give
a second reconstruction criterion involving braid generation and
a bimodule spanning condition. Under these hypotheses it suffices
to compare the labelled endomorphism towers through degree $r$.

We apply this criterion to show that the quantum group category
$\mathcal{C}(F_4,4)$ is determined up to braided equivalence by
its modular data. We also prove that it admits a braid-reversing
autoequivalence, unique up to monoidal natural isomorphism.
The proof uses braid group representations on at most five strands.
\end{abstract}
\maketitle
\tableofcontents


\section{Introduction}
\label{sect: introduction}

In his classification of automorphisms of affine fusion rings, Gannon
showed that the fusion ring of the quantum group category
$\mathcal C(F_4,4)$ has a cyclic group of based automorphisms of order
$4$~\cite[\S3.8]{Gannon}. Its unique involution preserves the $S$-matrix
and inverts the twists. This raises the question of whether it is
induced by a braid-reversing autoequivalence of $\mathcal C(F_4,4)$.

More generally, suppose that we are given two braided fusion categories
$\mathcal C$ and $\mathcal D$ and a bijection between their simple
classes preserving the fusion rules. When is this bijection induced
by a braided equivalence? The question above is a special case of this
problem, with $\mathcal D=\mathcal C^{\mathrm{rev}}$.

In this paper we give sufficient conditions for the existence and
uniqueness of such an equivalence in terms of the endomorphism algebras
of finitely many tensor powers of a simple generator. We apply our
results to quantum group fusion categories of types $G_2$ and $F_4$.

The interest in braid reversal for $\mathcal C(F_4,4)$ stems in part
from its possible connection with the extended Haagerup subfactor.
Morrison, Snyder and Thurston~\cite[Remark~6.105]{MST} record an
observation of the first two authors relating the dimensions of
objects in $\mathcal C(F_4,4)$ to those arising from this subfactor.
They also explain how a braid-reversing autoequivalence of
$\mathcal C(F_4,4)$ would follow from their conjectural equivalences
in the quantum exceptional series.
Edie-Michell~\cite[\S7]{EM22} suggested that such an autoequivalence
might be used to construct the Drinfeld center of the extended
Haagerup fusion category by modular grafting.
A construction of the autoequivalence using vertex operator algebras
was given in~\cite{F4Orbifold}.

Our recognition theorem for $\mathcal C(F_4,4)$ is as follows.
Let $\mathcal D$ be a modular fusion category over $\mathbb C$.
By Theorem~\ref{thm:F4-recognition}, any bijection between the
simple classes of $\mathcal C(F_4,4)$ and $\mathcal D$ preserving
the unit, the normalized $S$-matrix and the twists is induced by
a braided equivalence, unique up to monoidal natural isomorphism.
We do not assume that $\mathcal D$ is unitary.
For braid reversal we take
$\mathcal D=\mathcal C(F_4,4)^{\mathrm{rev}}$ and use the involution
mentioned above (Corollary~\ref{cor:F4-braiding-reversal}).

Morrison~\cite{Morrison26} gave explicit $F$- and $R$-matrices
defining a category with the modular data of $\mathcal C(F_4,4)$.
Corollary~\ref{cor:F4-Morrison} identifies this category over
$\mathbb C$ with $\mathcal C(F_4,4)$, answering the question
in~\cite[\S10]{Morrison26}.

\medskip
\noindent\textbf{Finite reconstruction.}
We work over an algebraically closed field $\Bbbk$ of characteristic
$0$ unless otherwise specified.

Let $X$ be a simple object of a fusion category $\mathcal C$.
The fusion rules determine the multiplicities of simple objects in
the tensor powers of $X$, and hence the isomorphism classes of the
algebras $A_n(X)=\operatorname{End}(X^n)$.
To reconstruct the category one needs to know how these algebras
are related by the two embeddings of $A_n(X)$ into $A_{n+1}(X)$
given by tensoring on the left and on the right.
We call the collection of these algebras and embeddings the
\emph{two-sided endomorphism tower} of $X$.

The problem of determining the relative position of the two
embeddings already arises in degree three.
Suppose that $X$ is self-dual and that $X^2$ is a direct sum of
$d$ pairwise nonisomorphic simple objects.
By rigidity, the space $\operatorname{Hom}(X,X^3)$ has dimension $d$.
It admits two decompositions into one-dimensional subspaces,
obtained by decomposing the tensor product of the first two or
the last two factors of $X^3$.
In a braided fusion category, if the eigenvalues of $c_{X,X}$
on the simple summands of $X^2$ are distinct, these are precisely
the eigenspace decompositions of the two standard generators of
the braid group $B_3$.
Thus the relative position of the two decompositions can be studied
by means of the representation theory of $B_3$.

In Section~\ref{sect: planar reconstruction} we establish a finite
reconstruction theorem for fusion categories.
Let $X\in\mathcal C$ and $Y\in\mathcal D$ be simple self-dual objects
and suppose that $X^N$ and $X^{N-2}$ have the same simple constituents
for some $N\geq2$.
By Theorem~\ref{thm:finite-reconstruction}, any isomorphism of their
two-sided endomorphism towers through degree $N$ preserving the
idempotents projecting onto the unit summands of $X^2$ and $Y^2$
extends uniquely to the full towers.
By Theorem~\ref{thm:tower-reconstruction}, it induces a tensor
equivalence $\langle X^2\rangle\simeq\langle Y^2\rangle$.
In particular, if $X^r$ and $Y^r$ contain all simple objects of
their respective categories for some $r\geq1$, comparison through
degree $r+2$ suffices to obtain a tensor equivalence
$\mathcal C\simeq\mathcal D$ (Corollary~\ref{cor:finite-cutoff}).
In the braided case, the equivalence is braided or braid-reversing
if the isomorphism in degree $2$ identifies $c_{X,X}$ with $c_{Y,Y}$
or $c_{Y,Y}^{-1}$, respectively
(Corollary~\ref{cor:finite-braided-reconstruction}).

Following Kazhdan and Wenzl~\cite[\S2]{KW93}, we use the inclusion of the
unit in $X^2$ to realize morphism spaces between even tensor powers of $X$
as corners of endomorphism algebras. To reduce reconstruction to finitely
many degrees, we observe that once the sets of simple constituents have
stabilized, every endomorphism of $X^{n+1}$ is a sum of morphisms factoring
through $X^{n-1}$. This allows us to recover $A_{n+1}(X)$ from the inclusion
$A_{n-1}(X)\subset A_n(X)$ by means of the algebraic basic
construction, as developed in Goodman, de la Harpe and
Jones~\cite[\S2.6]{GHJ} (see also~\cite{KN,Kadison12}).
The main point is that the conditional expectations needed to iterate
this construction are determined by the two-sided tower in the preceding
degrees. We can thus extend the tower isomorphisms inductively, preserving
both tensor embeddings. The argument uses neither a pivotal nor a unitary
structure.

\medskip
\noindent\textbf{Trivalent objects and braided reconstruction.}
In Section~\ref{sect: finite reconstruction} we consider nontrivial
simple objects $X$ with unique quadratic and cubic invariants up to
scalar, which we call \emph{trivalent}
(Definition~\ref{def:trivalent-object}).
Our terminology is suggested by the notion of a trivalent category
introduced by Morrison, Peters and Snyder~\cite[Definition~2.1]{MPS}.
Equivalently, $X$ is self-dual and occurs in $X^2$ with multiplicity
one. Such objects occur naturally in the representation theory of
symmetry groups of nonassociative algebras, including those associated
with $G_2$ and $F_4$.
The inclusion $X\hookrightarrow X^2$ allows us to relate consecutive
tensor powers and leads to another method of reconstruction.

We study the problem of extending an isomorphism of two-sided
endomorphism towers through one more degree.
The matrix blocks of $A_{n+1}(X)$ indexed by simple objects occurring
for the first time in $X^{n+1}$ constitute what we call its
\emph{new part} $\overline A_{n+1}(X)$.
For $n\geq2$, the remaining blocks form the ideal generated by the
projection onto the copy of $X^n$ in $X^{n+1}$ obtained by applying
the inclusion $X\hookrightarrow X^2$ to the last tensor factor.
Compression to this copy of $X^n$ of endomorphisms of the form
$a\otimes1_X$, $a\in A_n(X)$, defines a linear operator on $A_n(X)$,
which we call the \emph{transfer operator}.
Under suitable generation and spanning hypotheses, the problem of
extending a labelled tower isomorphism through degree $n+1$ reduces
to comparing the new parts in degree $n+1$ and the transfer operators
in degree $n$ (Theorem~\ref{thm:generator-one-step-extension}).

In the braided case we are particularly interested in objects $X$
for which the natural homomorphism
$\Bbbk[B_n]\to A_n(X)$ is surjective for every $n\geq2$.
We call such objects \emph{braid-generating}.
For a simple self-dual object this property can be verified in
finitely many degrees. Namely, if $X^N$ and $X^{N-2}$ have the same
simple constituents for some $N\geq3$, it suffices to verify
surjectivity for $2\leq n<N$
(Corollary~\ref{cor:finite-braid-generation}).

Suppose that $X$ and $Y$ are braid-generating objects of braided
fusion categories $\mathcal C$ and $\mathcal D$, respectively.
Let $U\mapsto U'$ be a bijection of simple classes preserving the
unit and taking $X$ to $Y$.
If the corresponding multiplicity spaces
\[
 \operatorname{Hom}_{\mathcal C}(U,X^n)
 \quad\text{and}\quad
 \operatorname{Hom}_{\mathcal D}(U',Y^n)
\]
are isomorphic as $B_n$-modules, conjugation by intertwiners identifies
the corresponding matrix blocks of $A_n(X)$ and $A_n(Y)$.
Compatibility of the resulting algebra isomorphisms with both tensor
embeddings follows from the compatibility of the braid group actions
with the two standard embeddings of $B_n$ into $B_{n+1}$.
We call an isomorphism of towers \emph{labelled} if the correspondence
of matrix blocks in all degrees is induced by a single bijection
of simple classes.

Our finite criterion for braided equivalence
(Corollary~\ref{cor:finite-braided-equivalence}) is as follows.
Let $X\in\mathcal C$ and $Y\in\mathcal D$ be trivalent objects of
braided fusion categories and suppose that every simple object of
$\mathcal C$ occurs in $X^m$ and every simple object of $\mathcal D$
occurs in $Y^m$ for some $m\geq3$.
Assume that the braid group actions generate the endomorphism
algebras of the tensor powers of both objects through degree $m+1$,
and that $X$ satisfies the bimodule spanning property of
Definition~\ref{def:bimodule-spanning} in degree $m$.
Then a labelled isomorphism of two-sided endomorphism towers through
degree $m$ identifying $c_{X,X}$ with $c_{Y,Y}$ gives rise to a
braided equivalence $\mathcal C\simeq\mathcal D$ inducing the
prescribed bijection of simple classes.
Such an equivalence is unique up to monoidal natural isomorphism.

Morrison, Peters and Snyder~\cite[Corollary~8.8 and \S9]{MPS}
classified braided trivalent categories with generator $X$ satisfying
$\dim\operatorname{Hom}(\mathbf1,X^4)\leq4$ and singled out the case
of dimension $5$ for further study.
Morrison, Snyder and Thurston~\cite[Theorem~1]{MST} obtained skein
relations for trivalent ribbon categories with
$\dim\operatorname{Hom}(\mathbf1,X^4)\leq5$.

\medskip
\noindent\textbf{Applications to exceptional quantum groups.}
In Section~\ref{sect:quantum-centralizer-new-parts} we give an
alternative proof of Edie-Michell's description
\cite[Theorem~1.1]{EM22} of the groups of braided autoequivalences
of the quantum group fusion categories $\mathcal C(G_2,k)$.
These groups are trivial except at level $4$, where the group is
cyclic of order $2$.
Using the results of Martirosyan and Wenzl
\cite[Theorem~5.5 and Lemma~6.2]{MW26} on braid group representations
in categories of type $G_2$, we compare the endomorphism towers of
the simple objects of highest weights $\omega_1$ and $2\omega_2$
in $\mathcal C(G_2,4)$.
Both objects are trivalent and every simple object occurs in the
fourth tensor power of each of them.
We apply Corollary~\ref{cor:finite-braided-equivalence} with $m=4$
to realize the nontrivial based automorphism of the fusion ring
by a braided autoequivalence.

In Sections~\ref{sect: F4 category} and~\ref{sect: tower comparison}
we turn to the recognition of $\mathcal C(F_4,4)$ from its modular
data. We show that these data determine the labelled endomorphism
tower of a suitable generator through degree four, together with
the braid group actions.

In Section~\ref{sect: F4 category} we study the modular data and
fusion rules of $\mathcal C(F_4,4)$.
We take $X$ to be the simple object of highest weight $\omega_4$.
It is trivalent, its tensor square is a direct sum of five pairwise
nonisomorphic simple objects, and every simple object occurs in $X^4$.
By Bantay's trace formula~\cite[Eq.~(3)]{Bantay97}, the modular data
determine the eigenvalue of $c_{X,X}$ on each simple summand of $X^2$.
These five eigenvalues are distinct
(Lemma~\ref{lem:F4-braiding-eigenvalues}).

The multiplicities of the simple constituents of $X^3$ are at most
five. In \S\ref{subsect: braid representations} we establish the
irreducibility of the braid group representations on the corresponding
multiplicity spaces and use the classification of Tuba and Wenzl
\cite[Theorem~2.9]{TW} to show that their isomorphism classes are
determined by the modular data.
This determines the labelled endomorphism tower through degree three.

The advantage of the one-step extension theorem becomes apparent in
degree four. The multiplicities of the simple constituents of $X^4$
are as large as $20$, while the seven simple objects occurring for
the first time in $X^4$ have multiplicities $1,2,3,3,3,6,6$
(Table~\ref{tab:F4-generator-fusion}).
Thus
\[
 \dim A_4(X)=1820,\qquad \dim\overline A_4(X)=104.
\]
For the purpose of extending the tower isomorphism, the only
four-strand representations that need to be compared separately
are those corresponding to the new part $\overline A_4(X)$.

In \S\ref{subsect: F4 all-degree generation} we show that these
representations, after a suitable normalization, factor through
a Birman--Murakami--Wenzl algebra~\cite{BW89,Mur87}.
We use the representation theory of these algebras to determine
the new part in degree four and to establish braid generation in
degrees four and five.
In \S\ref{subsect:F4-lower comparison} we show that the modular data
also determine the transfer operator in degree three.
The spanning properties established in
\S\ref{subsect:F4-bimodule-spanning} then allow us to apply
Theorem~\ref{thm:generator-one-step-extension} to reconstruct the
labelled tower through degree four and
Corollary~\ref{cor:finite-braided-equivalence} with $m=4$ to prove
the recognition theorem.
All calculations in this paper can be carried out by hand.

Finally, in \S\ref{subsect: reversal equivalence} we deduce that the
group of braided autoequivalences of $\mathcal C(F_4,4)$ is trivial
and that the braid-reversing autoequivalence inducing the involution
of the fusion ring is unique up to monoidal natural isomorphism.
It interchanges the simple objects of highest weights $\omega_4$
and $2\omega_1$ and defines an action of $\mathbb Z/2\mathbb Z$
on the underlying fusion category.
We also show that the class of $\mathcal C(F_4,4)$ in the Witt group
of non-degenerate braided fusion categories has order two.

\medskip
\noindent\textbf{Acknowledgments.}
The author's work was supported by the National Science Foundation
under Grant No.\ DMS-2302267.


\section{Reconstruction from endomorphism towers}
\label{sect: planar reconstruction}

In this section we recall the reconstruction method of Kazhdan and
Wenzl~\cite[\S2]{KW93} in a form adapted to simple self-dual objects in
fusion categories. We include the proof since we do not assume a
braiding or a pivotal structure. We then use the algebraic basic
construction to obtain a finite reconstruction theorem.

Related reconstruction methods occur in the
theory of standard invariants of subfactors~\cite{Ocneanu,Popa,Chen}
and planar algebras~\cite{JonesPA,Ghosh,Yamagami,HPT,HPTU}.
Here the reconstruction data consist only of the endomorphism algebras,
the two tensor embeddings, and the idempotent corresponding to the unit summand.

We assume that tensor categories are strict.
We write $X^n=X^{\otimes n}$,
$X^0=\mathbf1$, and $1_U=\operatorname{id}_U$.
For an object \(X\) of \(\mathcal C\), let \(\langle X\rangle\) denote the fusion subcategory generated by \(X\). If \(X\) is simple and self-dual, then \(\langle X^2\rangle=\langle X\rangle_{\mathrm{ad}}\), where the subscript \(\mathrm{ad}\) denotes the adjoint subcategory.

\subsection{Two-sided endomorphism towers}
\label{subsect:two-sided-towers}

\begin{definition}\label{def:two-sided-tower}
The \emph{two-sided endomorphism tower} of a simple object $X$ in a fusion
category $\mathcal C$ consists of $A_n(X)=\operatorname{End}_{\mathcal C}(X^n)$,
$n\geq0$, with the unital embeddings $R_n^X(f)=f\otimes1_X$ and
$L_n^X(f)=1_X\otimes f$ into $A_{n+1}(X)$.
An isomorphism of the towers of $X$ and $Y$ consists of unital
$\Bbbk$-algebra isomorphisms $\phi_n:A_n(X)\to A_n(Y)$ satisfying
$\phi_{n+1}R_n^X=R_n^Y\phi_n$ and $\phi_{n+1}L_n^X=L_n^Y\phi_n$
for all $n\geq0$.
\end{definition}

Since $A_0(X)=A_0(Y)=\Bbbk$, $\phi_0$ is the identity. For $f\in A_m(X)$
and $g\in A_n(X)$, the factorization
$f\otimes g=(f\otimes1_{X^n})(1_{X^m}\otimes g)$ gives
\begin{equation}\label{eq:tower-tensor}
\phi_{m+n}(f\otimes g)=\phi_m(f)\otimes\phi_n(g).
\end{equation}

Suppose that $X$ is simple and self-dual. Let $p_X\in A_2(X)$ be the
central idempotent corresponding to the unit summand of $X^2$. Choose
duality maps $b_X:\mathbf1\to X^2$ and $a_X:X^2\to\mathbf1$, regarding
$X$ as its own dual. Since the unit occurs in $X^2$ with multiplicity $1$,
the scalar $d_X=a_Xb_X$ is nonzero. Set $v_X=d_X^{-1}a_X$, so that
$v_Xb_X=1$ and $b_Xv_X=p_X$.
We read string diagrams from bottom to top; a thick strand labelled $r$
represents $r$ parallel strands (omitted for $r=0$). We depict $b_X$,
$v_X$ and $p_X$ as follows:
\[
b_X=\frdiagram{
  \draw[fr strand] (0,0.55) .. controls (0,0.08) and (0.45,0.08) .. (0.45,0.55);
},\qquad
v_X=\frdiagram{
  \draw[fr strand] (0,0) .. controls (0,0.47) and (0.45,0.47) .. (0.45,0);
},\qquad
p_X=\frdiagram{
  \draw[fr strand] (0,0) .. controls (0,0.34) and (0.45,0.34) .. (0.45,0);
  \draw[fr strand] (0,0.78) .. controls (0,0.44) and (0.45,0.44) .. (0.45,0.78);
}.
\]
Thus the cap represents the normalized evaluation $v_X$, and the
duality identities read
\begin{equation}\label{eq:tower-contractions}
(v_X\otimes1_X)(1_X\otimes b_X)
=(1_X\otimes v_X)(b_X\otimes1_X)=d_X^{-1}1_X.
\end{equation}

Note that $d_X^2=|X|^2$, the squared norm of $X$ in the sense
of~\cite[\S2.1]{ENO}. Indeed, with our choice of duality maps
we have $X^*=X$ and $\operatorname{Tr}_X(1_X)=d_X$.

On any tensor power of $X$, let $p_i$ denote the endomorphism acting
by $p_X$ on factors $i,i+1$ and by the identity elsewhere.

\begin{lemma}\label{lem:cup-transfer}
The idempotents $p_i$ satisfy the Temperley--Lieb relations
$p_ip_{i\pm1}p_i=d_X^{-2}p_i$ and $p_ip_j=p_jp_i$ for $|i-j|>1$.
Moreover,
\[
b_X\otimes1_{X^2}=d_X^2p_1p_2(1_{X^2}\otimes b_X),
\]
\[
v_X\otimes1_{X^2}=d_X^2(1_{X^2}\otimes v_X)p_2p_1.
\]
\end{lemma}

\begin{proof}
The idempotents $p_i$ and $p_j$ commute for $|i-j|>1$ since they
act on disjoint pairs of factors. Two applications of
\eqref{eq:tower-contractions} give
\[
p_1p_2p_1=\frdiagram{
  \draw[fr strand] (0,0) .. controls (0,0.3) and (0.43,0.3) .. (0.43,0);
  \draw[fr strand] (0,0.64) .. controls (0,0.34) and (0.43,0.34) .. (0.43,0.64);
  \draw[fr strand] (0.86,0)--(0.86,0.64);
  \draw[fr strand] (0.43,0.64) .. controls (0.43,0.94) and (0.86,0.94) .. (0.86,0.64);
  \draw[fr strand] (0.43,1.28) .. controls (0.43,0.98) and (0.86,0.98) .. (0.86,1.28);
  \draw[fr strand] (0,0.64)--(0,1.28);
  \draw[fr strand] (0,1.28) .. controls (0,1.58) and (0.43,1.58) .. (0.43,1.28);
  \draw[fr strand] (0,1.92) .. controls (0,1.62) and (0.43,1.62) .. (0.43,1.92);
  \draw[fr strand] (0.86,1.28)--(0.86,1.92);
}
=d_X^{-2}\frdiagram{
  \draw[fr strand] (0,0) .. controls (0,0.3) and (0.43,0.3) .. (0.43,0);
  \draw[fr strand] (0,1.92) .. controls (0,1.62) and (0.43,1.62) .. (0.43,1.92);
  \draw[fr strand] (0.86,0)--(0.86,1.92);
}=d_X^{-2}p_1.
\]
The calculation for $p_2p_1p_2$ is analogous. Tensoring with identities
gives the other Temperley--Lieb relations.

The last two assertions follow by applying each of the following
consequences of~\eqref{eq:tower-contractions} twice, with identities
on the unused factors:
\[
\frdiagram{
  \draw[fr strand] (0,0)--(0,0.64);
  \draw[fr strand] (0.43,0.64) .. controls (0.43,0.24) and (0.86,0.24) .. (0.86,0.64);
  \draw[fr strand] (0,0.64) .. controls (0,0.94) and (0.43,0.94) .. (0.43,0.64);
  \draw[fr strand] (0,1.28) .. controls (0,0.98) and (0.43,0.98) .. (0.43,1.28);
  \draw[fr strand] (0.86,0.64)--(0.86,1.28);
}
=d_X^{-1}\frdiagram{
  \draw[fr strand] (0,1.28) .. controls (0,0.88) and (0.43,0.88) .. (0.43,1.28);
  \draw[fr strand] (0.86,0)--(0.86,1.28);
},\qquad
\frdiagram{
  \draw[fr strand] (0,0) .. controls (0,0.3) and (0.43,0.3) .. (0.43,0);
  \draw[fr strand] (0,0.64) .. controls (0,0.34) and (0.43,0.34) .. (0.43,0.64);
  \draw[fr strand] (0.86,0)--(0.86,0.64);
  \draw[fr strand] (0,0.64)--(0,1.28);
  \draw[fr strand] (0.43,0.64) .. controls (0.43,1.04) and (0.86,1.04) .. (0.86,0.64);
}
=d_X^{-1}\frdiagram{
  \draw[fr strand] (0,0) .. controls (0,0.4) and (0.43,0.4) .. (0.43,0);
  \draw[fr strand] (0.86,0)--(0.86,1.28);
}\,.\qedhere
\]
\end{proof}

\subsection{Reconstruction from the full tower}
\label{subsect:full-tower-reconstruction}

For related reconstruction results in the braided case, see Tuba and
Wenzl~\cite[Proposition~4.6]{TWBCD}, who follow Bruguières, and
Copeland~\cite[\S5.1]{Copeland}.

\begin{theorem}\label{thm:tower-reconstruction}
Let $X\in\mathcal C$ and $Y\in\mathcal D$ be simple self-dual objects in
fusion categories. Suppose that an isomorphism
$(\phi_n)_{n\geq0}$ of their two-sided endomorphism towers satisfies
$\phi_2(p_X)=p_Y$. There is a $\Bbbk$-linear tensor equivalence
$F:\langle X^2\rangle\xrightarrow{\sim}\langle Y^2\rangle$ with
isomorphisms $\eta_n:F(X^{2n})\to Y^{2n}$ compatible with tensor products
and the unit, such that
\[
\eta_n F(f)\eta_n^{-1}=\phi_{2n}(f)\qquad(n\geq0,\ f\in A_{2n}(X)).
\]
If $X^2$ and $Y^2$ generate $\mathcal C$ and $\mathcal D$, respectively,
then $F$ is an equivalence of the ambient categories.
\end{theorem}

\begin{proof}
Choose duality maps for $Y$ as above and write $Z=X^2$, $W=Y^2$. The map
$\phi_3$ preserves both shifted copies of the unit idempotent.
Applying $\phi_3$ to the relation $p_1p_2p_1=d_X^{-2}p_1$
of Lemma~\ref{lem:cup-transfer} gives $d_X^2=d_Y^2$,
since $p_1\ne0$.

We first construct $F$ on the tensor powers of $Z$, regarded as formal
objects, with morphism spaces $\operatorname{Hom}_{\mathcal C}(Z^m,Z^n)$
and tensor product given by addition of exponents. Use the same convention
for $W$. For $N\geq m$, embed $Z^m$ as a retract of $Z^N$ by
\[
\iota^X_{m,N}=1_{Z^m}\otimes b_X^{\otimes(N-m)},\qquad
\pi^X_{m,N}=1_{Z^m}\otimes v_X^{\otimes(N-m)}.
\]
The corresponding idempotent is
$q^X_{m,N}=\iota^X_{m,N}\pi^X_{m,N}=1_{Z^m}\otimes p_X^{\otimes(N-m)}$.
Use superscript $Y$ for the analogous maps for $W$.
By~\eqref{eq:tower-tensor}, $\phi_{2N}(q^X_{m,N})=q^Y_{m,N}$.
For $N\geq m,n$ we have an isomorphism
\[
\operatorname{Hom}_{\mathcal C}(Z^m,Z^n)\longrightarrow
q^X_{n,N}A_{2N}(X)q^X_{m,N},\qquad
f\longmapsto\widehat f_N=\iota^X_{n,N}f\pi^X_{m,N}.
\]
In the following diagram the rows of cups and caps have $N-n$ and $N-m$
terms, respectively:
\[
\widehat f_N=\frdiagram{
  \draw[fr bundle] (0,0)--(0,0.68);
  \draw[fr bundle] (0,1.05)--(0,1.73);
  \draw[fr box] (-0.25,0.68) rectangle (0.25,1.05);
  \node at (0,0.865) {$f$};
  \node[fr label,anchor=east] at (-0.09,0.18) {$2m$};
  \node[fr label,anchor=east] at (-0.09,1.55) {$2n$};
  \draw[fr strand] (0.68,0) .. controls (0.68,0.45) and (1.1,0.45) .. (1.1,0);
  \draw[fr strand] (1.8,0) .. controls (1.8,0.45) and (2.22,0.45) .. (2.22,0);
  \draw[fr strand] (0.68,1.73) .. controls (0.68,1.28) and (1.1,1.28) .. (1.1,1.73);
  \draw[fr strand] (1.8,1.73) .. controls (1.8,1.28) and (2.22,1.28) .. (2.22,1.73);
  \node[fr label,anchor=center] at (1.45,0.12) {$\cdots$};
  \node[fr label,anchor=center] at (1.45,1.61) {$\cdots$};
  \node[fr label,anchor=center] at (1.45,0.5) {$N-m\text{ caps}$};
  \node[fr label,anchor=center] at (1.45,1.23) {$N-n\text{ cups}$};
}.
\]
The inverse isomorphism sends $h$ to $\pi^X_{n,N}h\iota^X_{m,N}$.
Set $F(Z^m)=W^m$
and define
\begin{equation}\label{eq:tower-corner}
F(f)=\pi^Y_{n,N}\,\phi_{2N}(\widehat f_N)\,\iota^Y_{m,N}.
\end{equation}
Since $\widehat f_{N+1}=\widehat f_N\otimes p_X$, its image at level $N+1$
is $\phi_{2N}(\widehat f_N)\otimes p_Y$. The extra factors cancel in
\eqref{eq:tower-corner} by $v_Yp_Yb_Y=1$, so $F(f)$ is
independent of $N$. For composable $f:Z^m\to Z^n$ and $g:Z^n\to Z^\ell$,
take $N\geq m,n,\ell$. Then $\widehat g_N\widehat f_N=\widehat{gf}_N$
since $\pi^X_{n,N}\iota^X_{n,N}=1_{Z^n}$, and the identity of $Z^m$
corresponds to $q^X_{m,N}$. Thus $F$ is a linear functor. The family
$(\phi_n^{-1})$ gives the inverse on each morphism space. On
$\operatorname{End}(Z^m)$, taking $N=m$ gives $F=\phi_{2m}$.

We check tensor compatibility. The rightmost insertion
$1_{Z^n}\otimes b_X$ and retraction $1_{Z^n}\otimes v_X$ both have corner
representative $1_{Z^n}\otimes p_X$ at level $n+1$. Hence $F$ sends them
to the corresponding maps for $Y$. Tensoring the last two identities of
Lemma~\ref{lem:cup-transfer} with identities on either side allows us to
move an insertion or a retraction of the unit one $Z$-factor to the left.
The endomorphism factors in these identities are products of the $p_i$
in $A_{2n+2}(X)$, which $F$ preserves by~\eqref{eq:tower-tensor}. Since
$d_X^2=d_Y^2$, descending induction shows that $F$ sends
$1_{Z^i}\otimes b_X\otimes1_{Z^j}$ and $1_{Z^i}\otimes v_X\otimes1_{Z^j}$
to $1_{W^i}\otimes b_Y\otimes1_{W^j}$ and $1_{W^i}\otimes v_Y\otimes1_{W^j}$,
respectively, for all $i,j\geq0$.

Every $f:Z^m\to Z^n$ factors as $\pi^X_{n,N}\widehat f_N\iota^X_{m,N}$,
where $\iota^X_{m,N}$ and $\pi^X_{n,N}$ are composites of cups and caps.
Tensoring each factor on either side with $1_{Z^r}$ gives a shifted
endomorphism or a composite of the same cups or caps. Applying $F$ to
these factors therefore gives $F(f\otimes1_{Z^r})=F(f)\otimes1_{W^r}$
and $F(1_{Z^r}\otimes f)=1_{W^r}\otimes F(f)$. For $g:Z^r\to Z^s$,
the factorization $f\otimes g=(1_{Z^n}\otimes g)(f\otimes1_{Z^r})$
gives $F(f\otimes g)=F(f)\otimes F(g)$. This makes $F$ a tensor
equivalence of the formal power categories with identity tensor and unit
constraints.

Extending $F$ to finite direct sums and then to direct summands gives
the required tensor equivalence, since every object of $\langle X^2\rangle$
(respectively, $\langle Y^2\rangle$) is a direct summand of a finite direct
sum of powers of $Z$ (respectively, $W$). In particular, the summand of
$Z^n$ defined by $e\in A_{2n}(X)$ goes to the summand defined by
$\phi_{2n}(e)$. The identifications $F(Z^n)\cong W^n$ give the required
coherent isomorphisms $\eta_n$.
\end{proof}

\begin{corollary}\label{cor:braided-tower-reconstruction}
Under the hypotheses of Theorem~\ref{thm:tower-reconstruction}, suppose
that $\mathcal C$ and $\mathcal D$ are braided. If $\phi_2(c_{X,X})=c_{Y,Y}$,
then $F$ is braided. If $\phi_2(c_{X,X})=c_{Y,Y}^{-1}$, then $F$ is a
braided equivalence $\langle X^2\rangle\to\langle Y^2\rangle^{\mathrm{rev}}$,
where the reverse braiding is $c^{\mathrm{rev}}_{U,V}=c_{V,U}^{-1}$.
\end{corollary}

\begin{proof}
Replacing the braiding of $\mathcal D$ by its reverse if necessary,
it suffices to consider the first assertion. By compatibility with the
left and right tensor embeddings, the maps $\phi_n$ send each elementary
braid operator for $X$ to the corresponding operator for $Y$. The
hexagon identities express $c_{X^{2m},X^{2n}}$ as
a product of these operators in $A_{2m+2n}(X)$. Since $F$ realizes
$\phi_{2m+2n}$, it preserves the braiding on even powers. The assertion
for direct sums and summands follows by naturality.
\end{proof}

Corollary~\ref{cor:braided-tower-reconstruction} also follows from
Kazhdan and Wenzl~\cite[Propositions~2.1, 2.2(b) and Lemma~2.1]{KW93}.
The monoidal algebras associated with $X^2$ and $Y^2$ are of type $N=1$
in their terminology, with compatibility of the braiding with the unit
inclusions following from naturality. By~\eqref{eq:tower-tensor} and the
hexagon identities, the maps $\phi_{2n}$ identify the braided diagonal
parts (using the reverse braiding on the target when necessary), and
$\phi_2(p_X)=p_Y$ is the marking in Proposition~2.2(b). Since $X^2$ and $Y^2$
generate their respective even subcategories, their theorem gives the
asserted braided equivalence.

\begin{remark}\label{rem:even-subcategory}
The nontrivial invertible object of $\operatorname{Vec}_{\mathbb Z/2}$
and the unit of $\operatorname{Vec}$ have the same tower. Each algebra
is $\Bbbk$, both embeddings are the identity, and the unit idempotent
is $1$. Both even subcategories are equivalent to $\operatorname{Vec}$,
although the two objects generate different fusion categories.
\end{remark}

\begin{samepage}
\begin{remark}\label{rem:generator-marking}
If an idempotent $q\in A_{2r}(X)$, $r\geq1$, has image isomorphic to $X$
and $\phi_{2r}(q)$ has image isomorphic to $Y$, then $F(X)\cong Y$.
Indeed, the idempotents exhibit $X$ and $Y$ as corresponding summands in
the even subcategories. The idempotent $q$ selects a single copy of $X$
and need not be central. If the marked objects $X$ and $Y$ generate
their ambient categories, then their squares do as well, so $F$ is an
equivalence of the ambient categories.
\end{remark}
\end{samepage}

\begin{remark}\label{rem:duality-choice}
By simplicity, a change of duality maps rescales $b_X$ by some
$\lambda\in\Bbbk^\times$. The duality identities force the new evaluation
to be $\lambda^{-1}a_X$. Thus $d_X$ and $p_X$ are unchanged and the new
retraction is $\lambda^{-1}v_X$. Write $\mu$ for the
corresponding scalar for $b_Y$.
For $f:Z^m\to Z^n$, formula~\eqref{eq:tower-corner} gives
$F'(f)=(\mu/\lambda)^{n-m}F(f)$. Thus
$(\mu/\lambda)^n1_{W^n}$ are the components of a monoidal natural
isomorphism $F\to F'$ which extends to the completions.
\end{remark}

\subsection{The basic construction and finite reconstruction}
\label{subsect:basic-construction}
Our approach to finite reconstruction is motivated by the theory of
standard invariants of finite-depth subfactors~\cite{Jones83,Ocneanu,Popa94}.
We use the algebraic form of the Jones basic construction developed in
Goodman, de la Harpe and Jones~\cite[\S2.6]{GHJ}; see also~\cite{KN,Kadison12}.
For the planar-algebra formulation, see~\cite[\S2.6]{JP11}.
Kodiyalam and Tupurani~\cite{KT} give explicit finite presentations of
finite-depth subfactor planar algebras.

Let $\mathcal C$ be a fusion category and $X\in\mathcal C$ a simple
self-dual object. Write $A_n=A_n(X)$ and, for $n\geq1$, put
$p_n=1_{X^{n-1}}\otimes p_X\in A_{n+1}$.
Thus $p_1=p_X$ and $p_n=L_n(p_{n-1})$ for $n\geq2$.
Define a conditional expectation $E_n:A_n\to A_{n-1}$ by
\begin{equation}\label{eq:finite-contraction}
E_n(a)=(1_{X^{n-1}}\otimes v_X)(a\otimes1_X)(1_{X^{n-1}}\otimes b_X).
\end{equation}
In the notation of \S\ref{subsect:two-sided-towers},
\[
E_n(a)=\frdiagram{
  \draw[fr bundle] (0,0)--(0,1.65);
  \draw[fr strand] (0.68,0.5) .. controls (0.68,0.07) and (1.16,0.07) .. (1.16,0.5);
  \draw[fr strand] (0.68,0.5)--(0.68,1.15);
  \draw[fr strand] (1.16,0.5)--(1.16,1.15);
  \draw[fr strand] (0.68,1.15) .. controls (0.68,1.58) and (1.16,1.58) .. (1.16,1.15);
  \draw[fr box] (-0.2,0.65) rectangle (0.88,1);
  \node at (0.34,0.825) {$a$};
  \node[fr label,anchor=east] at (-0.07,0.13) {$n-1$};
}.
\]
We omit the indices on the embeddings when their domains are clear.
It follows directly from the definition and $v_Xb_X=1$ that
$E_n(R(h)aR(k))=hE_n(a)k$ and $E_n(R(h))=h$ for $h,k\in A_{n-1}$.
Thus $E_n$ is an $A_{n-1}$-bimodule retraction of $R_{n-1}$.
The following is the form of the basic construction we need
(cf.~\cite[Proposition~2.6.9]{GHJ}).

\begin{lemma}\label{lem:algebraic-basic-construction}
For $n\geq1$, let $I_n$ be the span of $R_n(A_n)p_nR_n(A_n)$.

\begin{enumerate}
\item[(i)]
$I_n$ is the ideal of maps in $A_{n+1}$ factoring through finite
direct sums of $X^{n-1}$. 
Regarding $A_n$ as a right $A_{n-1}$-module
via $R_{n-1}$, we have an algebra isomorphism
$I_n\cong\operatorname{End}_{A_{n-1}}(A_n)$ taking $p_n$ to
$R_{n-1}E_n$.

\item[(ii)]
If $X^{n+1}$ and $X^{n-1}$ have the same simple constituents,
then $I_n=A_{n+1}$ and $R_n(a)$ corresponds to left multiplication
by $a$ under the above isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
By rigidity, the maps
\begin{equation}\label{eq:basic-construction-rigidity}
A_n\to\operatorname{Hom}(X^{n-1},X^{n+1}),\quad
a\mapsto R_n(a)(1_{X^{n-1}}\otimes b_X)
\end{equation}
and
\begin{equation}\label{eq:basic-construction-rigidity'}
A_n\to\operatorname{Hom}(X^{n+1},X^{n-1}),\quad
a\mapsto(1_{X^{n-1}}\otimes v_X)R_n(a)
\end{equation}
are linear isomorphisms.

The two maps and their respective inverses are given by the following
diagrams:
\[
\begin{aligned}
a&\longmapsto \frdiagram{
  \draw[fr bundle] (0,0)--(0,1.35);
  \draw[fr strand] (0.65,0.46) .. controls (0.65,0.06) and (1.1,0.06) .. (1.1,0.46);
  \draw[fr strand] (0.65,0.46)--(0.65,1.35);
  \draw[fr strand] (1.1,0.46)--(1.1,1.35);
  \draw[fr box] (-0.2,0.7) rectangle (0.85,1.04);
  \node at (0.325,0.87) {$a$};
  \node[fr label,anchor=east] at (-0.07,0.12) {$n-1$};
}\,,&\qquad f&\longmapsto d_X\frdiagram{
  \draw[fr bundle] (0,0)--(0,1.35);
  \draw[fr strand] (0.65,0.63)--(0.65,1.35);
  \draw[fr strand] (1.1,0.63)--(1.1,0.96);
  \draw[fr strand] (1.55,0)--(1.55,0.96);
  \draw[fr strand] (1.1,0.96) .. controls (1.1,1.36) and (1.55,1.36) .. (1.55,0.96);
  \draw[fr box] (-0.2,0.27) rectangle (1.3,0.63);
  \node at (0.55,0.45) {$f$};
  \node[fr label,anchor=east] at (-0.07,0.1) {$n-1$};
}\,,\\[3pt]
a&\longmapsto \frdiagram{
  \draw[fr bundle] (0,0)--(0,1.35);
  \draw[fr strand] (0.65,0)--(0.65,0.89);
  \draw[fr strand] (1.1,0)--(1.1,0.89);
  \draw[fr strand] (0.65,0.89) .. controls (0.65,1.29) and (1.1,1.29) .. (1.1,0.89);
  \draw[fr box] (-0.2,0.3) rectangle (0.85,0.64);
  \node at (0.325,0.47) {$a$};
  \node[fr label,anchor=east] at (-0.07,0.12) {$n-1$};
}\,,&\qquad g&\longmapsto d_X\frdiagram{
  \draw[fr bundle] (0,0)--(0,1.35);
  \draw[fr strand] (0.65,0)--(0.65,0.73);
  \draw[fr strand] (1.1,0.41) .. controls (1.1,0.01) and (1.55,0.01) .. (1.55,0.41);
  \draw[fr strand] (1.1,0.41)--(1.1,0.73);
  \draw[fr strand] (1.55,0.41)--(1.55,1.35);
  \draw[fr box] (-0.2,0.73) rectangle (1.3,1.09);
  \node at (0.55,0.91) {$g$};
  \node[fr label,anchor=east] at (-0.07,0.12) {$n-1$};
}\,.
\end{aligned}
\]
Here $f:X^{n-1}\to X^{n+1}$ and $g:X^{n+1}\to X^{n-1}$; the factors
$d_X$ in the inverses follow from~\eqref{eq:tower-contractions}.
Since $b_Xv_X=p_X$, the composites of the corresponding
morphisms are $R_n(a)p_nR_n(b)$, so $I_n$ is precisely the
ideal of endomorphisms factoring through finite direct sums
of $X^{n-1}$.

Regarding $\operatorname{Hom}(X^{n-1},X^{n+1})$ as a right
$A_{n-1}$-module via precomposition, we have an algebra homomorphism
\[
I_n\to
\operatorname{End}_{A_{n-1}}(\operatorname{Hom}(X^{n-1},X^{n+1})),
\qquad u\mapsto(f\mapsto uf).
\]
It is an isomorphism since, for each common simple constituent of
$X^{n-1}$ and $X^{n+1}$ of multiplicities $r$ and $s$, respectively,
it is the standard isomorphism
$M_s(\Bbbk)\cong\operatorname{End}_{M_r(\Bbbk)}
(M_{s\times r}(\Bbbk))$ given by left multiplication.

The isomorphism~\eqref{eq:basic-construction-rigidity}
identifies precomposition by $h\in A_{n-1}$ with right
multiplication by $R_{n-1}(h)$.
Under the resulting algebra isomorphism
$I_n\cong\operatorname{End}_{A_{n-1}}(A_n)$,
the element $R_n(a)p_nR_n(b)$ acts by
\[
c\mapsto aR_{n-1}(E_n(bc)),
\]
by~\eqref{eq:finite-contraction}.
In particular, $p_n$ corresponds to $R_{n-1}E_n$. This proves (i).

If $X^{n+1}$ and $X^{n-1}$ have the same simple constituents,
then $X^{n+1}$ is a direct summand of a finite direct sum of copies
of $X^{n-1}$. Hence $I_n$ contains the identity of $A_{n+1}$ by (i)
and thus $I_n=A_{n+1}$.
Under~\eqref{eq:basic-construction-rigidity}, postcomposition by
$R_n(a)$ corresponds to left multiplication by $a$. This proves (ii).
\end{proof}

Let $\Sigma_n(X)$ denote the set of isomorphism classes of simple
constituents of $X^n$. Since $\mathbf1$ is a summand of $X^2$,
we have $\Sigma_n(X)\subseteq \Sigma_{n+2}(X)$.

\begin{lemma}\label{lem:stabilization}
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item
For $n\geq2$,
\begin{equation}\label{eq:finite-fullness}
A_n=\operatorname{span}R(A_{n-1})p_{n-1}R(A_{n-1})
\quad\Longleftrightarrow\quad \Sigma_n(X)=\Sigma_{n-2}(X).
\end{equation}
These conditions hold for all sufficiently large $n$.
Moreover, once they hold in some degree, they hold in every
subsequent degree.

\item
For $n\geq2$ and $a,b\in A_{n-1}$,
\begin{equation}\label{eq:finite-contraction-span}
E_n(R(a)p_{n-1}R(b))=d_X^{-2}ab.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:algebraic-basic-construction}, the ideal
$I_{n-1}$ is the sum of the matrix blocks of $A_n$ corresponding
to the simple constituents of $X^{n-2}$. This proves
\eqref{eq:finite-fullness}.
If $\Sigma_n(X)=\Sigma_{n-2}(X)$, then tensoring with $X$ gives
$\Sigma_{n+1}(X)=\Sigma_{n-1}(X)$.
Since the increasing sequence
$\Sigma_0(X)\subseteq \Sigma_2(X)\subseteq \Sigma_4(X)\subseteq\cdots$
eventually stabilizes, this proves (i).

By the Temperley--Lieb relations of
Lemma~\ref{lem:cup-transfer},
\[
p_nR_n(p_{n-1})p_n=d_X^{-2}p_n.
\]
Composing on the left with $1_{X^{n-1}}\otimes v_X$ and
on the right with $1_{X^{n-1}}\otimes b_X$, we obtain
$E_n(p_{n-1})=d_X^{-2}1_{X^{n-1}}$.
The bimodule property of $E_n$ gives
\eqref{eq:finite-contraction-span}, proving (ii).
\end{proof}

In particular, if $n\geq3$ and $\Sigma_n(X)=\Sigma_{n-2}(X)$,
then the two-sided endomorphism tower through degree $n$
together with $p_X$ determines the conditional expectation $E_n$,
since $d_X^2$ is determined by the relation in
Lemma~\ref{lem:cup-transfer}.

An isomorphism of two-sided endomorphism towers \emph{through
degree $N$} is a family $(\phi_n)_{0\leq n\leq N}$ as in
Definition~\ref{def:two-sided-tower}, with the compatibility
conditions imposed for $0\leq n<N$.

\begin{theorem}\label{thm:finite-reconstruction}
Let $X\in\mathcal C$ and $Y\in\mathcal D$ be simple self-dual objects
in fusion categories. Suppose that $\Sigma_N(X)=\Sigma_{N-2}(X)$ for some
$N\geq2$. Any isomorphism $(\phi_n)_{0\leq n\leq N}$ of their
two-sided endomorphism towers satisfying $\phi_2(p_X)=p_Y$
extends uniquely to the full towers and induces a tensor equivalence
$F:\langle X^2\rangle\xrightarrow{\sim}\langle Y^2\rangle$
as in Theorem~\ref{thm:tower-reconstruction}.
\end{theorem}

\begin{proof}
The compatibility of the maps $\phi_n$ with the left and right
embeddings and the equality $\phi_2(p_X)=p_Y$ imply that $\phi_N$
identifies the spans in~\eqref{eq:finite-fullness} for $X$ and $Y$.
By Lemma~\ref{lem:stabilization}(i), we have $\Sigma_N(Y)=\Sigma_{N-2}(Y)$,
and the spanning condition holds in both towers in all degrees
$n\geq N$.

If $N=2$, then $X$ and $Y$ are invertible, so all the tower
algebras are $\Bbbk$ and the assertion is immediate.
Henceforth assume $N\geq3$.

Applying $\phi_3$ to the Temperley--Lieb relation
$p_1p_2p_1=d_X^{-2}p_1$ of Lemma~\ref{lem:cup-transfer},
we obtain $d_X^2=d_Y^2$. Assume the
isomorphism is defined through degree $n\geq N$. By the stabilization
condition and Lemma~\ref{lem:algebraic-basic-construction}(ii), we identify
$A_{n+1}(X)$
with $\operatorname{End}_{A_{n-1}(X)}(A_n(X))$, and similarly for $Y$.
For $a\in A_n(X)$ and $h\in A_{n-1}(X)$ we have
$\phi_n(aR^X(h))=\phi_n(a)R^Y(\phi_{n-1}(h))$. Thus conjugation
$T\mapsto\phi_n T\phi_n^{-1}$ gives an algebra isomorphism between
these module endomorphism algebras. Let $\phi_{n+1}$ be the induced
isomorphism $A_{n+1}(X)\to A_{n+1}(Y)$. 
We have $\phi_{n+1}R_n^X=R_n^Y\phi_n$ since conjugation
by $\phi_n$ takes left multiplication by $a$ to left
multiplication by $\phi_n(a)$.

It follows from~\eqref{eq:finite-fullness} and~\eqref{eq:finite-contraction-span} that
$\phi_{n-1}E_n^X=E_n^Y\phi_n$. Indeed, on a spanning product
$R^X(a)p_{n-1}^XR^X(b)$ both sides give
$d_X^{-2}\phi_{n-1}(ab)$, since $d_X^2=d_Y^2$.
Consequently, conjugation carries $R_{n-1}^XE_n^X$ to $R_{n-1}^YE_n^Y$.
By Lemma~\ref{lem:algebraic-basic-construction}(i),
we have $\phi_{n+1}(p_n^X)=p_n^Y$, and hence for $a,b\in A_n(X)$,
\begin{equation}\label{eq:finite-extension}
\phi_{n+1}\bigl(R^X(a)p_n^XR^X(b)\bigr)
=R^Y(\phi_n(a))p_n^YR^Y(\phi_n(b)).
\end{equation}

It remains to show that $\phi_{n+1}L_n^X=L_n^Y\phi_n$.
By~\eqref{eq:finite-fullness}, it suffices to check this equality
on the elements $R(a)p_{n-1}R(b)$ for $a,b\in A_{n-1}(X)$.
Since $LR=RL$ and $L(p_{n-1})=p_n$, we have
\[
L(R(a)p_{n-1}R(b))=R(L(a))p_nR(L(b)).
\]
The desired equality now follows from~\eqref{eq:finite-extension}
and the induction hypothesis
$\phi_nL_{n-1}^X=L_{n-1}^Y\phi_{n-1}$.

Any algebra isomorphism $A_{n+1}(X)\to A_{n+1}(Y)$ extending
$\phi_n$ and compatible with both $L_n$ and $R_n$ must send
$p_n^X=L_n^X(p_{n-1}^X)$ to $p_n^Y$ and hence must
satisfy~\eqref{eq:finite-extension}. Since the elements
$R(a)p_nR(b)$ span $A_{n+1}(X)$, such an isomorphism is unique.
This completes the induction.
Theorem~\ref{thm:tower-reconstruction} gives the stated equivalence.
\end{proof}

\begin{corollary}\label{cor:finite-cutoff}
Let $X\in\mathcal C$ and $Y\in\mathcal D$ be simple self-dual objects in
fusion categories. Suppose that, for some $r\geq1$,
every simple object of $\mathcal C$ occurs in $X^r$ and every simple
object of $\mathcal D$ occurs in $Y^r$. An isomorphism of their two-sided
endomorphism towers through degree $r+2$ preserving the unit idempotents
extends uniquely to the full towers. In particular, $\mathcal C$ and
$\mathcal D$ are tensor equivalent.
\end{corollary}

\begin{proof}
Since $\Sigma_r(X)$ is the set of all simple classes of $\mathcal C$,
$\Sigma_r(X)=\Sigma_{r+2}(X)$. Apply Theorem~\ref{thm:finite-reconstruction}
with $N=r+2$. The unit is a summand of $X^r$, so $X^r$ is a summand
of $X^r\otimes X^r$. Thus every simple object occurs in $X^{2r}$ and
$\langle X^2\rangle=\mathcal C$. Similarly, $\langle Y^2\rangle=\mathcal D$.
\end{proof}


\section{Trivalent objects and reconstruction}
\label{sect: finite reconstruction}

In the preceding section we used the self-duality of a simple object to
relate its tensor powers whose degrees differ by two. We now consider
objects possessing, in addition to a unique quadratic invariant, a unique
cubic invariant. Such objects carry an intrinsic nonassociative
multiplication, which allows us to relate consecutive tensor powers and
gives rise to another method of reconstruction.

\subsection{Trivalent objects}
\label{subsect:trivalent-objects}

Many familiar nonassociative algebras carry a nondegenerate invariant
bilinear form. In some important examples, equivariance with respect
to a group of symmetries determines both the multiplication and the
bilinear form up to scalar. For instance, every nonzero
$SL_2$-equivariant multiplication on the adjoint representation
$\mathfrak{sl}_2$ is proportional to the Lie bracket, and every
invariant bilinear form is proportional to the Killing form.
The same phenomenon occurs for the cross product on the imaginary
octonions and the projected Jordan product on the trace-zero
subspace of the Albert algebra, with symmetry groups $G_2$ and
$F_4$, respectively (see~\cite{SV}).
In representation-theoretic terms, this amounts to the uniqueness
of quadratic and cubic invariants.

\begin{definition}\label{def:trivalent-object}
A nontrivial simple object $Z$ of a fusion category is called
\emph{trivalent} if
\[
\dim\operatorname{Hom}(\mathbf1,Z^2)=
\dim\operatorname{Hom}(\mathbf1,Z^3)=1.
\]
Equivalently, $Z$ is self-dual and occurs in $Z^2$ with multiplicity one.
\end{definition}

Morrison, Peters and Snyder~\cite[Definition~2.1]{MPS} impose the same
dimension conditions in their definition of a trivalent category.
Here we consider trivalence as a property of an individual object,
without assuming pivotality, rotational invariance of the cubic tensor,
or generation of morphism spaces by the trivalent vertex.

\begin{proposition}\label{prop:trivalent-structure}
Let $Z$ be a trivalent object of a fusion category $\mathcal C$.
\begin{enumerate}
\item[(i)] The object $Z$ admits a nonzero multiplication
$v:Z^2\to Z$ and a nondegenerate pairing $b:Z^2\to\mathbf1$,
both unique up to nonzero scalar multiples.

\item[(ii)] There is a cube root of unity $\omega_Z$, independent
of the choices of $v$ and $b$, such that
\begin{equation}\label{eq:twisted-invariance}
b(v\otimes1_Z)=\omega_Z b(1_Z\otimes v).
\end{equation}

\item[(iii)] If $\mathcal C$ is braided, then $\omega_Z=1$.

\item[(iv)] If $\mathcal C$ is pivotal, then $Z$ is symmetrically
self-dual.

\item[(v)] The multiplication $v$ is not associative.
\end{enumerate}
\end{proposition}

For the scalar in~(ii), compare~\cite[\S7]{MPS}. In the setting of
trivalent categories, assertions~(iii) and~(iv) were proved by Morrison,
Peters and Snyder~\cite[Lemmas~8.2 and~2.2]{MPS}, respectively.

\begin{proof}
(i) Since $Z$ is self-dual and occurs in $Z^2$ with multiplicity
one, the spaces $\operatorname{Hom}(Z^2,\mathbf1)$ and
$\operatorname{Hom}(Z^2,Z)$ are one-dimensional. Every nonzero
element of the former space is nondegenerate by simplicity of $Z$.

(ii) Let $a:\mathbf1\to Z^2$ be the coevaluation corresponding
to $b$, so that
\[
(b\otimes1_Z)(1_Z\otimes a)
=(1_Z\otimes b)(a\otimes1_Z)=1_Z.
\]
We use this self-duality of $Z$ and the induced dualities on
tensor words in $Z$. Choose $u:Z\to Z^2$ such that $vu=1_Z$.
By multiplicity one, $v^*=\alpha u$ and $u^*=\beta v$
for some nonzero scalars $\alpha,\beta$.
Dualizing $vu=1_Z$ gives $\alpha\beta=1$.
Hence $v^{**}=v$ and $u^{**}=u$.
The duality identities also give $b^*=a$ and $a^*=b$.

Consider the rotation operator on
$\operatorname{Hom}(Z^3,\mathbf1)$ given by
\[
\rho(t)=b(1_Z\otimes t\otimes1_Z)(1_{Z^3}\otimes a).
\]
Writing $a_3$ and $b_3$ for the induced coevaluation and
evaluation of $Z^3$, respectively, we have
\[
\rho^3(t)
=b_3(1_{Z^3}\otimes t\otimes1_{Z^3})(1_{Z^3}\otimes a_3)
=t^{**}.
\]
For $t=b(v\otimes1_Z)$, the duality identities give
$\rho(t)=b(1_Z\otimes v)$, while $t^{**}=t$ by the preceding
observations.
Since $\operatorname{Hom}(Z^3,\mathbf1)$ is one-dimensional,
we have $\rho(t)=\omega_Z^{-1}t$ for some scalar $\omega_Z$.
It follows that $\omega_Z^3=1$.
Clearly, $\omega_Z$ is independent of the normalizations
of $b$ and $v$.

(iii) Suppose that $\mathcal C$ is braided. Since the elementary
braids are conjugate in $B_3$, they act identically on the
one-dimensional space $\operatorname{Hom}(Z^3,\mathbf1)$.
Hence so do $c_{Z^2,Z}$ and $c_{Z,Z^2}$.
Applying (ii) with $bc_{Z,Z}$ in place of $b$ and using
naturality of the braiding, we obtain
\[
b(1_Z\otimes v)c_{Z^2,Z}
=\omega_Z b(v\otimes1_Z)c_{Z,Z^2}.
\]
Cancelling the common action of the two block braidings gives
$b(1_Z\otimes v)=\omega_Z b(v\otimes1_Z)$.
Thus, by (ii), $\omega_Z^2=1$.
Since $\omega_Z^3=1$, we have $\omega_Z=1$.

(iv) Let $j:\operatorname{Id}_{\mathcal C}\to(-)^{**}$
be a pivotal structure. With respect to the self-duality
chosen in (ii), write $j_Z=\varepsilon1_Z$.
By monoidality and naturality of $j$,
\[
j_Zv=v^{**}(j_Z\otimes j_Z).
\]
Since $v^{**}=v$, we obtain $\varepsilon v=\varepsilon^2v$,
whence $\varepsilon=1$. Thus the chosen self-duality of $Z$
is symmetric with respect to the pivotal structure.

(v) Put
\[
\Delta=(v\otimes1_Z)(1_Z\otimes a):Z\to Z^2.
\]
Since $(1_Z\otimes b)(\Delta\otimes1_Z)=v\ne0$
by the duality identities, we have $\Delta\ne0$.
Since $Z$ occurs in $Z^2$ with
multiplicity one, semisimplicity implies that $v\Delta\ne0$.
On the other hand, $va=0$, since $Z\not\cong\mathbf1$.
If $v$ were associative, we would have
\[
v\Delta
=v(v\otimes1_Z)(1_Z\otimes a)
=v(1_Z\otimes v)(1_Z\otimes a)
=v(1_Z\otimes va)=0,
\]
a contradiction.
\end{proof}

A nonassociative algebra is called \emph{metrized} if it is
equipped with a nondegenerate symmetric bilinear form $b$
invariant under multiplication, i.e., $b(xy,z)=b(x,yz)$.
Without the symmetry requirement, such an algebra is called
\emph{pseudo-metrized} (see~\cite[\S2]{Bordemann}).
Thus, a trivalent object in a braided pivotal fusion category
carries a metrized nonassociative algebra structure, with symmetry
understood with respect to the pivotal structure. The nonzero
multiplication and the pairing are unique up to independent rescaling.

Definition~\ref{def:trivalent-object} and
Proposition~\ref{prop:trivalent-structure} apply more generally
to semisimple rigid tensor categories with simple unit, in
particular to representation categories of reductive algebraic
groups.

\begin{example}
\begin{enumerate}
\item[(i)] Let $\mathfrak g$ be a simple Lie algebra.
Its adjoint representation is trivalent unless $\mathfrak g$
is of type $A_r$, $r\geq2$. Indeed, the multiplicity of the
adjoint representation in its tensor square is equal to the
number of nonzero Dynkin labels of the highest root
\cite{KingWybourne}. This number is two in type $A_r$, $r\geq2$,
and one otherwise.

\item[(ii)] Let $\mathbb O$ be the octonion algebra and let
$Z=\mathbb O_0$ be its trace-zero subspace. The automorphism
group $G_2$ of $\mathbb O$ acts irreducibly on $Z$
\cite[Chapters 1 and 2]{SV}. The tensor product decomposition
\[
Z^2\cong\mathbf1\oplus Z\oplus V_{14}\oplus V_{27},
\]
where the subscripts indicate the dimensions of the irreducible
representations, shows that $Z$ is trivalent.
Its multiplication is the octonionic cross product
$v(x,y)=\frac12(xy-yx)$, and its invariant pairing is the
restriction of the bilinear form associated with the
octonionic norm. The resulting metrized algebra is a simple
Malcev algebra which is not a Lie algebra.

\item[(iii)] Let $J$ be the Albert algebra, with Jordan
multiplication denoted by $\circ$, and let $Z=J_0$ be its
trace-zero subspace. The automorphism group $F_4$ of $J$
acts irreducibly on $Z$ \cite[Chapters 5 and 7]{SV}.
The tensor product decomposition
\[
Z^2\cong\mathbf1\oplus Z\oplus V_{52}
\oplus V_{273}\oplus V_{324}
\]
shows that $Z$ is trivalent. Its multiplication and invariant
pairing are given by
\[
v(x,y)=x\circ y-\frac13\operatorname{tr}(x\circ y)1_J,
\qquad
b(x,y)=\operatorname{tr}(x\circ y).
\]
The resulting metrized algebra is commutative but is not
itself a Jordan algebra. The original Albert algebra is
recovered by adjoining the unit and restoring the scalar
component of the multiplication.

\item[(iv)] The two-dimensional standard representation $Z$
of $S_3$ is trivalent, since
$Z^2\cong\mathbf1\oplus\operatorname{sgn}\oplus Z$.

Realize $Z$ as the subspace of $\Bbbk^3$ defined by
$x_1+x_2+x_3=0$. Its multiplication and invariant pairing
are given by
\[
v(x,y)=(x_1y_1,x_2y_2,x_3y_3)
-\frac13 b(x,y)(1,1,1),
\qquad
b(x,y)=\sum_{i=1}^3 x_i y_i.
\]

\item[(v)] The nontrivial simple object $Z$ of a Fibonacci
fusion category is trivalent, since $Z^2\cong\mathbf1\oplus Z$.
This gives an example of a metrized nonassociative algebra
in a nonsymmetric braided fusion category equipped with
its spherical structure.
\end{enumerate}
\end{example}

The multiplication of a trivalent object $Z$ determines a
canonical idempotent $e_Z\in A_2(Z)$. More generally, suppose
that $Z$ is a simple object occurring in $Z^2$ with multiplicity
one. Choose morphisms $u:Z\to Z^2$ and $v:Z^2\to Z$ such that
$vu=1_Z$. Then $e_Z=uv$ is the central idempotent corresponding
to the summand $Z$ of $Z^2$ and is independent of the choice
of $u$ and $v$.


\subsection{New parts and the generator corner}
\label{subsect:generator-propagation}

Let $Z$ be a simple object of a fusion category. Write
$A_n=A_n(Z)$ and $\Sigma_n=\Sigma_n(Z)$.
Following Martirosyan and Wenzl~\cite[\S1.6]{MW19}
(cf.~\cite[\S4.6]{GHJ}), we define the \emph{new-part algebra}
$\overline A_n$ as the quotient of $A_n$ by the sum of the blocks
indexed by simples occurring in $Z^r$ for some $0\leq r<n$.
The tensor embeddings induce commuting shifts
$\overline R_n,\overline L_n:\overline A_n\to\overline A_{n+1}$,
which need not be injective.

\begin{definition}\label{def:degree-two-generation}
We say that the endomorphism tower of $Z$ is
\emph{generated in degree two} if, for every $n\geq2$,
the algebra $A_n$ is generated by the subalgebras
$1_{Z^{i-1}}\otimes A_2\otimes1_{Z^{n-i-1}}$, $1\leq i<n$.
\end{definition}

Equivalently, $A_n$ is generated by $R(A_{n-1})$
and $L(A_{n-1})$ for every $n\geq3$.

To relate consecutive tensor powers, we now assume that $Z$
occurs in $Z^2$ with multiplicity one, and choose $u$ and $v$
as in~\S\ref{subsect:trivalent-objects}.
For $n\geq1$, put
\[
J_n=1_{Z^{n-1}}\otimes u,
\qquad K_n=1_{Z^{n-1}}\otimes v,
\qquad e_n=J_nK_n.
\]
Thus $J_n:Z^n\to Z^{n+1}$, $K_n:Z^{n+1}\to Z^n$,
$K_nJ_n=1$ and $e_n=1_{Z^{n-1}}\otimes e_Z$.
We call $e_nA_{n+1}e_n$ the \emph{generator corner} of $A_{n+1}$
and $A_{n+1}e_nA_{n+1}$ its \emph{generator ideal}.

For self-dual $Z$ and $n\geq3$, we have
$\overline A_n=A_n/(A_ne_{n-1}A_n)$, since the generator ideal consists
of the blocks indexed by $\Sigma_{n-1}$.

The map 
\begin{equation}
\label{eq:iota}
\iota_n:A_n\to e_nA_{n+1}e_n: 
a \mapsto J_naK_n
\end{equation}
 is an algebra isomorphism. Define the \emph{transfer operator}
\begin{equation}
\label{eq:Tn}
T_n:A_n\to A_n: a \mapsto K_nR(a)J_n. 
\end{equation}
Since $Z$ occurs in $Z^2$ with multiplicity $1$, the maps $\iota_n$
and $T_n$ are independent of the choice of $u$ and $v$.
The definitions give
\begin{equation}\label{eq:generator-compression}
\iota_n(T_n(a))=e_nR(a)e_n.
\end{equation}

We also use $R$ and $L$ for tensoring morphisms with the identity on $Z$.
For $n\geq2$ and $a\in A_{n-1}$,
tensor product functoriality gives
\begin{equation}\label{eq:generator-interchange}
R^2(a)J_n=J_nR(a),
\qquad K_nR^2(a)=R(a)K_n.
\end{equation}
Here $a$ acts on the first $n-1$ factors, while $u$ or $v$ acts on the
remaining factor or factors. The definitions also give
\begin{equation}\label{eq:generator-left-shift}
J_n=L(J_{n-1}),\qquad K_n=L(K_{n-1}).
\end{equation}

\begin{lemma}\label{lem:generator-transfer}
For $n\geq2$, the map $T_n$ is an $R(A_{n-1})$-bimodule map and
satisfies $T_nL=LT_{n-1}$. In particular, for $a,b,c\in A_{n-1}$,
\begin{equation}\label{eq:generator-transfer}
T_n(R(a)L(b)R(c))=R(a)L(T_{n-1}(b))R(c).
\end{equation}
\end{lemma}

\begin{proof}
For $a,c\in A_{n-1}$ and $d\in A_n$,
\eqref{eq:generator-interchange} gives
\[
T_n(R(a)dR(c))=K_nR^2(a)R(d)R^2(c)J_n=R(a)T_n(d)R(c).
\]
The equality $T_nL=LT_{n-1}$ follows from $LR=RL$ and
\eqref{eq:generator-left-shift}.
\end{proof}

\begin{definition}\label{def:bimodule-spanning}
For $n\geq3$, we consider the following three spanning conditions,
where products denote linear spans.
\begin{enumerate}
\item[(i)] \emph{Algebra spanning:}
\begin{equation}\label{eq:generator-algebra-span}
A_n=R(A_{n-1})L(A_{n-1})R(A_{n-1}).
\end{equation}
\item[(ii)] \emph{Generator-ideal spanning:}
\begin{equation}\label{eq:generator-ideal-span}
A_ne_{n-1}A_n=R(A_{n-1})\iota_{n-1}(A_{n-1})R(A_{n-1}).
\end{equation}
\item[(iii)] \emph{Spanning of the new part:}
\begin{equation}\label{eq:new-part-span}
\overline A_n=\overline R(\overline A_{n-1})
\overline L(\overline A_{n-1})\overline R(\overline A_{n-1}).
\end{equation}
\end{enumerate}
We say that $Z$ has the \emph{bimodule spanning property} in degree $n$
if conditions (i) and (ii) hold.
\end{definition}

Clearly, algebra spanning implies spanning of the new part.
For self-dual $Z$, spanning of the new part is equivalent to
\[
A_n=R(A_{n-1})L(A_{n-1})R(A_{n-1})+A_ne_{n-1}A_n.
\]

\begin{remark}
For a tower generated in degree two, algebra spanning in degree three
is equivalent to Liu's Yang--Baxter relation~\cite[Definition~3.1]{LiuYB}
(which does not require braiding).
The generator $\rho$ of the Haagerup category $\mathcal H_3$
provides a nonbraided example of generation in degree two.
In degree three, generation follows from the basic construction
and inspection of the $F$-matrices in~\cite[Appendix~B]{OSW19}.
Higher degrees follow from the fusion rules and the basic construction.

In contrast, the tower of the two-dimensional irreducible
representation $Z$ of $S_3$ is not generated in degree two.
Indeed, the unit and sign summands of $Z^3$ afford identical
characters of both $R(A_2)$ and $L(A_2)$.
\end{remark}

Condition~\eqref{eq:generator-algebra-span} ensures that an
$R(A_{n-1})$-bimodule map on $A_n$ is determined by its restriction
to $L(A_{n-1})$. In particular, by~\eqref{eq:generator-transfer}, the two
embeddings and $T_{n-1}$ determine the transfer operator $T_n$
defined in~\eqref{eq:Tn}.

\begin{lemma}\label{lem:generator-ideal-span}
For $n\geq3$, condition~\eqref{eq:generator-ideal-span} is equivalent to
\begin{equation}\label{eq:generator-rectangular-spans}
\begin{aligned}
\operatorname{Hom}(Z^{n-1},Z^n)
 &=R(A_{n-1})J_{n-1}A_{n-1},\\
\operatorname{Hom}(Z^n,Z^{n-1})
 &=A_{n-1}K_{n-1}R(A_{n-1}).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Multiplying~\eqref{eq:generator-ideal-span} on the right and on the
left by $e_{n-1}$ gives the identities
\[
\begin{aligned}
A_ne_{n-1}&=R(A_{n-1})(e_{n-1}A_ne_{n-1}),\\
e_{n-1}A_n&=(e_{n-1}A_ne_{n-1})R(A_{n-1}).
\end{aligned}
\]
Conversely, multiplying these two identities gives
\eqref{eq:generator-ideal-span}. Composing the first identity on the
right with $J_{n-1}$ and the second on the left with $K_{n-1}$,
and using $e_{n-1}A_ne_{n-1}=J_{n-1}A_{n-1}K_{n-1}$, gives
\eqref{eq:generator-rectangular-spans}. The converse follows by
composition with $K_{n-1}$ and $J_{n-1}$, respectively.
\end{proof}

\begin{proposition}\label{prop:generator-spans-propagate}
Suppose that $Z$ is self-dual and $m\geq3$.
\begin{enumerate}
\item[(i)] Suppose that $A_{m+1}$ is generated by the consecutive
copies of $A_2$. If generator-ideal spanning and spanning of the
new part hold in degree $m$, then generator-ideal spanning holds
in degree $m+1$.

\item[(ii)] If spanning of the new part holds in degrees $m$ and
$m+1$, and generator-ideal spanning holds in degree $m+1$,
then algebra spanning holds in degree $m+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Put $H=\operatorname{Hom}(Z^{m-1},Z^m)$ and
$M=R(A_m)J_mA_m$. By Lemma~\ref{lem:generator-ideal-span},
$
H=A_mJ_{m-1}
=R(A_{m-1})J_{m-1}A_{m-1}.
$
We claim that
\begin{equation}\label{eq:generator-forward-span}
M =R^2(A_{m-1})L(A_m)J_mA_m.
\end{equation}
The two spanning hypotheses in degree $m$ give
\[
A_m=R(A_{m-1})
\bigl(L(A_{m-1})+\iota_{m-1}(A_{m-1})\bigr)R(A_{m-1}).
\]
Apply $R$ and compose with $J_mA_m$. Using
\eqref{eq:generator-interchange}, we absorb the rightmost factor
into $A_m$. For $b\in A_{m-1}$, the two middle terms satisfy
\[
R(L(b))J_m=L(R(b)J_{m-1})\in L(H)
\]
and
\[
R(\iota_{m-1}(b))J_m
=L(R(J_{m-2}))\bigl[R(b)R(K_{m-1})J_m\bigr]
\in L(H)A_m.
\]
This proves $M\subseteq R^2(A_{m-1})L(H)A_m$.
The reverse inclusion follows by substituting the expression for $H$
and using $LR=RL$. So
\eqref{eq:generator-forward-span} follows from $H=A_mJ_{m-1}$.

By definition, $M$ is stable under left multiplication by $R(A_m)$.
By~\eqref{eq:generator-forward-span}, it is also stable under the
last consecutive copy of $A_2$: this copy commutes with
$R^2(A_{m-1})$ and preserves $L(H)$. These subalgebras generate
$A_{m+1}$, so $M$ is an $A_{m+1}$-submodule of
$\operatorname{Hom}(Z^m,Z^{m+1})$ containing $J_m$.
Since $K_mJ_m=1$, we have
\[
\operatorname{Hom}(Z^m,Z^{m+1})=A_{m+1}J_m\subseteq M,
\]
and hence equality. The same argument with compositions reversed
and $J$ and $K$ interchanged gives
\begin{equation}\label{eq:generator-backward-span}
\operatorname{Hom}(Z^{m+1},Z^m)
 =A_mK_mR(A_m)
 =A_mK_mL(A_m)R^2(A_{m-1}).
\end{equation}
Lemma~\ref{lem:generator-ideal-span} now gives generator-ideal
spanning in degree $m+1$.

(ii) Write $W_n=R(A_{n-1})L(A_{n-1})R(A_{n-1})$ and
$Q_n=A_ne_{n-1}A_n$.
By~\eqref{eq:generator-interchange} and
\eqref{eq:generator-left-shift}, for $a,b,c\in A_{m-1}$ we have
\begin{equation}\label{eq:generator-corner-calculation}
\iota_m(R(a)L(b)R(c))
=R^2(a)L(\iota_{m-1}(b))R^2(c).
\end{equation}
Thus $\iota_m(W_m)\subseteq W_{m+1}$.

Since the elements of $Q_m$ factor through direct sums of copies
of $Z^{m-1}$, so do those of $\iota_m(Q_m)$. Hence
Lemma~\ref{lem:algebraic-basic-construction}(i) gives
\[
\iota_m(Q_m)\subseteq R(A_m)p_mR(A_m)\subseteq W_{m+1}.
\]
Spanning of the new part in degree $m$ gives $A_m=W_m+Q_m$,
so $\iota_m(A_m)\subseteq W_{m+1}$.
By generator-ideal spanning in degree $m+1$,
\[
Q_{m+1}=R(A_m)\iota_m(A_m)R(A_m)\subseteq W_{m+1}.
\]
Spanning of the new part in degree $m+1$ now gives
$A_{m+1}=W_{m+1}$.
\end{proof}

\begin{corollary}\label{lem:generator-spans-propagate}
Suppose that $Z$ is self-dual, the tower is generated in degree two,
and $m\geq3$.
\begin{enumerate}
\item[(i)]
If $Z$ has the bimodule spanning property in degree $m$ and
$\Sigma_{m+1}(Z)=\Sigma_m(Z)$, then it has this property in every
degree $n\geq m$.

\item[(ii)]
Suppose that spanning of the new part holds in every degree $n\geq m$. If generator-ideal spanning holds in degree
$m$, then $Z$ has the bimodule spanning property in every degree $n>m$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The inclusion $Z\subset Z^2$ gives
$\Sigma_n(Z)\subseteq\Sigma_{n+1}(Z)$ for $n\geq1$.
Equality at one stage propagates by tensoring with $Z$, so the
supports are constant from degree $m$ onward.
Proposition~\ref{prop:generator-spans-propagate}(i) gives
generator-ideal spanning in degree $m+1$. Since the generator ideal
is then all of $A_{m+1}$, we have
\begin{equation}\label{eq:generator-full-span}
A_{m+1}=R(A_m)\iota_m(A_m)R(A_m).
\end{equation}
By~\eqref{eq:generator-corner-calculation} and algebra spanning
in degree $m$, the right-hand side is contained in
$R(A_m)L(A_m)R(A_m)$. This proves algebra spanning in degree $m+1$
and completes the induction.

(ii) Apply both parts of
Proposition~\ref{prop:generator-spans-propagate} successively.
\end{proof}

We now use the preceding results to extend isomorphisms of truncated
endomorphism towers.

An isomorphism of two-sided towers through degree $m$ will be called
\emph{labelled} if a single bijection between the simple classes
occurring in degrees $0,\ldots,m$ on the two sides induces the
bijection of central blocks in each degree.
In particular, the tensor units and the generators correspond.
When comparing two objects $X$ and $Y$, we indicate the corresponding
maps by $J_n^X,K_n^X,\iota_n^X,T_n^X$ and
$J_n^Y,K_n^Y,\iota_n^Y,T_n^Y$.

\begin{lemma}\label{lem:generator-corner-compatibility}
Let $X$ and $Y$ be simple objects in fusion categories.
Suppose that $X^2$ and $Y^2$ are multiplicity-free and contain
$X$ and $Y$, respectively.
Let $m\geq3$, and suppose that, for $Z=X,Y$, the algebra
$A_n(Z)$ is generated by the consecutive copies of $A_2(Z)$ for
$3\leq n<m$. Suppose that $\phi_n:A_n(X)\to A_n(Y)$,
$0\leq n\leq m$, form a labelled isomorphism of two-sided towers. Then
\begin{equation}\label{eq:generator-corner-compatibility}
\phi_{n+1}\iota_n^X=\iota_n^Y\phi_n
\qquad(1\leq n<m).
\end{equation}
\end{lemma}

\begin{proof}
The labelling gives $\phi_2(e_X)=e_Y$, and compatibility with $L$
gives $\phi_{n+1}(e_n^X)=e_n^Y$.
For $Z=X,Y$, let $z_S^{(n)}\in A_n(Z)$ denote the central idempotent
corresponding to a simple constituent $S$ of $Z^n$.
Since $J_n$ preserves isotypic components,
$\iota_n(z_S^{(n)})=z_S^{(n+1)}e_n$.
For $n=1,2$, the central idempotents span $A_n(Z)$, so the labelling
proves the assertion.

For $n\geq3$, we use induction and the identities
\[
\iota_n(R(a))=R^2(a)e_n,\qquad
\iota_n(L(a))=L(\iota_{n-1}(a)),\quad a\in A_{n-1}.
\]
Compatibility with $R$ and $L$ and the induction hypothesis show that
$\phi_{n+1}\iota_n^X$ and $\iota_n^Y\phi_n$ agree on
$R(A_{n-1}(X))$ and $L(A_{n-1}(X))$. These subalgebras generate
$A_n(X)$, proving the assertion.
\end{proof}

Together with~\eqref{eq:generator-compression}, the lemma gives
$\phi_nT_n^X=T_n^Y\phi_n$ for $1\leq n<m$.

\begin{theorem}[One-step extension]\label{thm:generator-one-step-extension}
Let $X$ and $Y$ be simple self-dual objects in fusion categories.
Suppose that $X^2$ and $Y^2$ are multiplicity-free and contain
$X$ and $Y$, respectively. Let $m\geq3$, and suppose that, for $Z=X,Y$, the algebra
$A_n(Z)$ is generated by the consecutive copies of $A_2(Z)$ for
$3\leq n\leq m+1$. Assume that generator-ideal spanning and spanning
of the new part hold for $X$ in degree $m$, and that
$\phi_n:A_n(X)\to A_n(Y)$, $0\leq n\leq m$, form a labelled
isomorphism of two-sided towers.

This isomorphism extends to a labelled isomorphism through degree
$m+1$ if and only if
\begin{enumerate}
\item[(i)] the transfer operators satisfy
\begin{equation}\label{eq:generator-transfer-compatibility}
\phi_mT_m^X=T_m^Y\phi_m;
\end{equation}
\item[(ii)] there is an algebra isomorphism
$\overline\phi_{m+1}:\overline A_{m+1}(X)\to\overline A_{m+1}(Y)$
such that
\[
\overline\phi_{m+1}\overline R_m^X
 =\overline R_m^Y\overline\phi_m,\qquad
\overline\phi_{m+1}\overline L_m^X
 =\overline L_m^Y\overline\phi_m,
\]
where $\overline\phi_m$ is induced by $\phi_m$.
\end{enumerate}
The extension is unique.
\end{theorem}

\begin{proof}
The proof of Lemma~\ref{lem:generator-corner-compatibility} shows that the spanning
assumptions in degree $m$ also hold for $Y$.
Proposition~\ref{prop:generator-spans-propagate}(i) gives generator-ideal
spanning in degree $m+1$ for both objects.
If an extension exists, Lemma~\ref{lem:generator-corner-compatibility}
applied in degree $m+1$ and
\eqref{eq:generator-compression} give~(i), while passage to the
new-part quotients gives~(ii).

Conversely, suppose that~(i) and~(ii) hold. Put
$M_Z=\operatorname{Hom}(Z^m,Z^{m+1})$ for $Z=X,Y$.
By Lemma~\ref{lem:generator-ideal-span}, we can define
$\Psi:M_X\to M_Y$ by
\begin{equation}\label{eq:generator-rectangular-comparison}
\Psi\left(\sum_i R(a_i)J_m^Xb_i\right)
 =\sum_i R(\phi_m(a_i))J_m^Y\phi_m(b_i).
\end{equation}
To check that $\Psi$ is well defined, put $f=\sum_i R(a_i)J_m^Xb_i$
and let $g$ be the sum on the right-hand side
of~\eqref{eq:generator-rectangular-comparison}. For $d\in A_m(X)$,
\[
\begin{aligned}
K_m^YR(\phi_m(d))g
 &=\sum_i T_m^Y(\phi_m(da_i))\phi_m(b_i)\\
 &=\phi_m(K_m^XR(d)f),
\end{aligned}
\]
by~\eqref{eq:generator-transfer-compatibility}.
If $f=0$, generator-ideal spanning in degree $m+1$ gives $hg=0$
for every $h\in\operatorname{Hom}(Y^{m+1},Y^m)$, so semisimplicity
implies $g=0$. The same construction with $\phi_m^{-1}$ gives the
inverse of $\Psi$. By definition,
\[
\Psi(R(a)fb)=R(\phi_m(a))\Psi(f)\phi_m(b)
\qquad(a,b\in A_m(X),\ f\in M_X).
\]

The generator ideal consists of the blocks indexed by $\Sigma_m(Z)$.
Semisimplicity therefore gives a canonical algebra isomorphism
\begin{equation}\label{eq:generator-module-reconstruction}
A_{m+1}(Z)\xrightarrow{\sim}
\operatorname{End}_{A_m(Z)}(M_Z)\oplus\overline A_{m+1}(Z),
\end{equation}
given by postcomposition and the quotient map; here $M_Z$ is a right
$A_m(Z)$-module by precomposition.
Conjugation by $\Psi$ on the first summand and $\overline\phi_{m+1}$
on the second define an algebra isomorphism
$\phi_{m+1}:A_{m+1}(X)\to A_{m+1}(Y)$.
The bimodule property of $\Psi$ and~(ii) give
$\phi_{m+1}R=R\phi_m$.
Since $\Psi$ identifies the corresponding right-module isotypic
components, the existing labelling is preserved. The isomorphism
$\overline\phi_{m+1}$ supplies the correspondence of new blocks.

To prove compatibility with $L$, first observe that
\begin{equation}\label{eq:generator-left-on-inclusion}
\Psi(L(a)J_m^X)=L(\phi_m(a))J_m^Y
\qquad(a\in A_m(X)).
\end{equation}
Indeed, $L(e_{m-1})J_m=J_m$, so both sides depend only on
$ae_{m-1}^X$. By generator-ideal spanning,
$A_m(X)e_{m-1}^X=R(A_{m-1}(X))\iota_{m-1}^X(A_{m-1}(X))$.
For $b,c\in A_{m-1}(X)$, we have
$L(R(b)\iota_{m-1}^X(c))J_m^X=R(L(b))J_m^XL(c)$.
The definition of $\Psi$ and corner compatibility now give
\eqref{eq:generator-left-on-inclusion}.

By~\eqref{eq:generator-forward-span}, the morphisms
$R^2(b)L(a)J_m^Xh$, with $b\in A_{m-1}(X)$ and $a,h\in A_m(X)$,
span $M_X$.
The algebra $A_m(X)$ is generated by $R(A_{m-1}(X))$ and
$L^{m-2}(A_2(X))$.
On the first subalgebra, compatibility with $L$ follows from
compatibility with $R$ and $RL=LR$.
For $t\in L^{m-2}(A_2(X))$, the operators $L(t)$ and
$L(\phi_m(t))$ act on the last two factors and commute with the
respective copies of $R^2(A_{m-1})$. Thus
\eqref{eq:generator-left-on-inclusion} and the bimodule property give
\[
\begin{aligned}
\Psi(L(t)R^2(b)L(a)J_m^Xh)
 &=\Psi(R^2(b)L(ta)J_m^Xh)\\
 &=R^2(\phi_{m-1}(b))L(\phi_m(ta))J_m^Y\phi_m(h)\\
 &=L(\phi_m(t))\Psi(R^2(b)L(a)J_m^Xh).
\end{aligned}
\]
This proves compatibility with $L$ on the first summand of
\eqref{eq:generator-module-reconstruction}; condition~(ii) gives it
on the second. Finally, the extension is unique since
$R(A_m(X))$ and $L(A_m(X))$ generate $A_{m+1}(X)$.
\end{proof}

If algebra spanning holds in degree $m$, condition~(i) is automatic
by~\eqref{eq:generator-transfer} and the compatibility of $T_{m-1}$.

\begin{corollary}\label{thm:generator-propagation}
Let $X$ and $Y$ be simple self-dual objects in fusion categories.
Suppose that $X^2$ and $Y^2$ are multiplicity-free and contain
$X$ and $Y$, respectively. Suppose that their towers are generated in degree two,
$m\geq3$, and
\begin{enumerate}
\item[(i)] $\Sigma_{m+1}(X)=\Sigma_m(X)$ and
$\Sigma_{m+1}(Y)=\Sigma_m(Y)$;
\item[(ii)] $X$ has the bimodule spanning property in degree $m$;
\item[(iii)] $\phi_n:A_n(X)\to A_n(Y)$, $0\leq n\leq m$,
form a labelled isomorphism of two-sided towers.
\end{enumerate}
Then $(\phi_n)_{n=0}^m$ extends uniquely to a labelled isomorphism of
the full two-sided towers.
\end{corollary}

\begin{proof}
Algebra spanning gives compatibility of the transfer operators,
and~(i) gives $\overline A_{m+1}(X)=\overline A_{m+1}(Y)=0$.
Theorem~\ref{thm:generator-one-step-extension} therefore extends the
isomorphism through degree $m+1$.
The support equalities persist by tensoring, and
Corollary~\ref{lem:generator-spans-propagate}(i) gives the bimodule
spanning property in every degree $n\geq m$. Iteration proves the
assertion.
\end{proof}

\subsection{Braid generation}
\label{subsect:braid-generation}

Let $Z$ be a simple object of a braided fusion category $\mathcal C$,
and let $B_n$ be the braid group on $n$ strands.
Write $A_n=A_n(Z)$ and $\Sigma_n=\Sigma_n(Z)$. The braid action gives an
algebra homomorphism $\rho_n:\Bbbk[B_n]\to A_n$ with
$\rho_n(\sigma_i)=1_{Z^{i-1}}\otimes c_{Z,Z}\otimes1_{Z^{n-i-1}}$.
We also write $\sigma_i$ for its image in $A_n$. Denote the image of
$\rho_n$ by $A_n^{\mathrm{br}}$.

\begin{definition}\label{def:braid-generating}
We call $Z$ \emph{braid-generating} if $\rho_n$ is surjective for
every $n\geq2$.
\end{definition}

This condition occurs as a hypothesis in Rowell and
Wang~\cite[Theorem~3.5(a)]{RW}.
The endomorphism tower of a braid-generating object is generated
in degree two in the sense of Definition~\ref{def:degree-two-generation}.

\begin{example}
The simple objects corresponding to the fundamental weight
$\omega_1$ in the quantum group fusion categories
$\mathcal C(A_r,k)$, $\mathcal C(B_r,k)$, and $\mathcal C(C_r,k)$
at positive integral levels $k$ are braid-generating.
Their endomorphism algebras are
quotients of the Hecke algebras in type $A$ and of the BMW
algebras in types $B$ and $C$
\cite{Jimbo86,Wenzl88,KW93,Wenzl90}.
The simple object of $\mathcal C(G_2,k)$ corresponding to the
7-dimensional fundamental representation of $G_2$ is also
braid-generating \cite[Theorem~5.5]{MW26};
see also~\cite{LZ06,Morrison11} for the generic case.
\end{example}

For each simple object $T\in \Sigma_n$ write
$H_{n,T}=\operatorname{Hom}(T,Z^n)$, with $B_n$ acting by
postcomposition. Since $A_n$ is the product of the matrix algebras
$\operatorname{End}(H_{n,T})$, the Jacobson density theorem
gives $A_n^{\mathrm{br}}=A_n$ precisely when these modules are irreducible
and pairwise nonisomorphic. Since $B_2$ is infinite cyclic, the equality
$A_2^{\mathrm{br}}=A_2$ holds if and only if $Z^2$ is
multiplicity-free and $c_{Z,Z}$ acts on its simple summands
by pairwise distinct scalars.

\begin{remark}
For a braid-generating $Z$ with $Z\subset Z^2$, the conditions in
Definition~\ref{def:bimodule-spanning} are left-right symmetric:
conjugation by the Garside half-twist interchanges $R(A_{n-1})$ and
$L(A_{n-1})$, and takes $e_{n-1}$ to $e_Z\otimes1_{Z^{n-2}}$.
\end{remark}

For an object $U$ and a simple object $T$, write
$[U:T]=\dim\operatorname{Hom}(T,U)$.

\begin{lemma}\label{lem:braid-restriction}
Let $n\geq2$ and $T\in\Sigma_n$.

\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item
With respect to the standard inclusion $B_{n-1}\subset B_n$,
we have an isomorphism of $B_{n-1}$-modules
\begin{equation}\label{eq:braid-restriction}
H_{n,T}\big|_{B_{n-1}}\cong
\bigoplus_{V\in\Sigma_{n-1}}
H_{n-1,V}\otimes\operatorname{Hom}(T,V\otimes Z).
\end{equation}

\item
Suppose that $A_{n-1}^{\mathrm{br}}=A_{n-1}$.
The restriction of any $B_n$-submodule $W\subseteq H_{n,T}$
to $B_{n-1}$ is a direct sum of irreducible modules $H_{n-1,V}$
with multiplicities $b_V$ satisfying
$0\leq b_V\leq[V\otimes Z:T]$.

\item
Suppose that $A_{n-1}^{\mathrm{br}}=A_{n-1}$.
If $T,T'\in\Sigma_n$ satisfy
$[V\otimes Z:T]\ne[V\otimes Z:T']$ for some $V\in\Sigma_{n-1}$,
then $H_{n,T}$ and $H_{n,T'}$ are nonisomorphic as $B_n$-modules.
\end{enumerate}
\end{lemma}

\begin{proof}
The maps $f\otimes g\mapsto(f\otimes1_Z)g$ identify the direct sum
in~\eqref{eq:braid-restriction} with $H_{n,T}$ as a $B_{n-1}$-module, proving (i).

Since $A_{n-1}^{\mathrm{br}}=A_{n-1}$, the $B_{n-1}$-modules
$H_{n-1,V}$ are irreducible and pairwise nonisomorphic.
The assertions in (ii) and (iii) now follow from
\eqref{eq:braid-restriction}.
\end{proof}

\begin{proposition}\label{prop:braid-propagation}
Suppose $Z$ is self-dual, $n\geq3$, and $A_{n-1}^{\mathrm{br}}=A_{n-1}$. Then $A_n^{\mathrm{br}}$
contains the sum of the matrix blocks of $A_n$ indexed by
$\Sigma_{n-2}$. We have $A_n^{\mathrm{br}}=A_n$ if and only if the modules
$H_{n,T}$ for $T\in \Sigma_n\setminus \Sigma_{n-2}$ are irreducible and pairwise
nonisomorphic. If $\Sigma_n=\Sigma_{n-2}$, then $A_m^{\mathrm{br}}=A_m$ for all
$m\geq n-1$.
\end{proposition}

\begin{proof}
Since the embeddings $R$ and $L$ preserve the braid-generated
subalgebras, our hypothesis implies that
$R(A_{n-1})\subseteq A_n^{\mathrm{br}}$ and
$p_{n-1}=L(p_{n-2})\in A_n^{\mathrm{br}}$.
Thus $A_n^{\mathrm{br}}$ contains the ideal $I_{n-1}$
spanned by the products $R(a)p_{n-1}R(b)$, $a,b\in A_{n-1}$.
By Lemma~\ref{lem:algebraic-basic-construction}(i),
this ideal is the sum of the matrix blocks of $A_n$
indexed by $\Sigma_{n-2}$.

Consequently, $A_n^{\mathrm{br}}=A_n$ if and only if the
composition
\[
\Bbbk[B_n]\xrightarrow{\rho_n} A_n\to A_n/I_{n-1}
\]
is surjective. Since $A_n/I_{n-1}$ is the product of the matrix
algebras $\operatorname{End}(H_{n,T})$ for
$T\in\Sigma_n\setminus\Sigma_{n-2}$, the second assertion follows
from the Jacobson density theorem.

If $\Sigma_n=\Sigma_{n-2}$, then by
Lemma~\ref{lem:stabilization}(i) we have
$\Sigma_m=\Sigma_{m-2}$ for all $m\geq n$.
Applying the first assertion inductively, we obtain
$A_m^{\mathrm{br}}=A_m$ for all $m\geq n-1$.
\end{proof}

\begin{corollary}\label{cor:finite-braid-generation}
Let $Z$ be simple and self-dual and suppose 
$\Sigma_N=\Sigma_{N-2}$ for some $N\geq3$. Then $Z$ is braid-generating if and only if
$\rho_n$ is onto for $2\leq n<N$.
\end{corollary}

\begin{proof}
The necessity is clear. The sufficiency follows by applying
Proposition~\ref{prop:braid-propagation} with $n=N$.
\end{proof}

\begin{corollary}\label{cor:braided-autoequivalence-fixing-generator}
Let $Z$ be simple, self-dual and braid-generating, with
$\langle Z^2\rangle=\mathcal C$. Every $\Bbbk$-linear braided
tensor autoequivalence $F$ of $\mathcal C$ with $F(Z)\cong Z$ is
monoidally naturally isomorphic to the identity.
\end{corollary}

\begin{proof}
Choose an isomorphism $u_1:F(Z)\xrightarrow{\sim}Z$.
The tensor structure of $F$ gives coherent isomorphisms
$u_n:F(Z^n)\to Z^n$ for $n\geq0$.
Since $F$ is braided, we have $u_nF(a)=au_n$ for every
elementary braid operator $a$, hence for all $a\in A_n$
by braid generation.

Rescaling $u_1$ by a scalar $\mu\in\Bbbk^\times$ rescales $u_n$
by $\mu^n$ without affecting conjugation by $u_n$.
Since $u_2F(b_Z)u_0^{-1}$ is a nonzero multiple of $b_Z$,
we may thus arrange that $u_2F(b_Z)=b_Zu_0$.
It follows that $u_0F(v_Z)=v_Zu_2$, since $v_Z$ is the unique
retraction of $b_Z$.

As in the proof of Theorem~\ref{thm:tower-reconstruction},
every morphism between even powers of $Z$ is a composition
of endomorphisms of even powers and morphisms obtained by
tensoring $b_Z$ and $v_Z$ with identities.
The preceding identities and tensor coherence therefore imply
that $(u_{2n})_{n\geq0}$ is natural on even powers of $Z$.
Passing to direct sums and direct summands, we obtain a monoidal
natural isomorphism $F\cong\operatorname{Id}_{\mathcal C}$.
\end{proof}

In particular, under the hypotheses of the preceding corollary,
a braided autoequivalence $F$ of $\mathcal C$ is determined,
up to monoidal natural isomorphism, by the isomorphism class
of $F(Z)$. Indeed, if $F(Z)\cong G(Z)$, then $G^{-1}F$ fixes $Z$.
Consequently, the natural homomorphism
\[
\operatorname{Aut}^{\mathrm{br}}(\mathcal C)
\longrightarrow
\operatorname{Aut}_{\mathrm{based}}(K_0(\mathcal C))
\]
is injective.

\subsection{Comparison of braided endomorphism towers}
\label{subsect:braided-tower-comparison}

\begin{corollary}\label{cor:finite-braided-reconstruction}
Under the hypotheses of Theorem~\ref{thm:finite-reconstruction}, suppose
$\mathcal C$ and $\mathcal D$ are braided. If $\phi_2(c_{X,X})=c_{Y,Y}$,
then $F$ is braided. If $\phi_2(c_{X,X})=c_{Y,Y}^{-1}$, then $F$ is a
braided equivalence $\langle X^2\rangle\to\langle Y^2\rangle^{\mathrm{rev}}$.
Under the hypotheses of Corollary~\ref{cor:finite-cutoff}, these are
equivalences of the ambient categories.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{cor:braided-tower-reconstruction} to the extended
tower isomorphism, using $c^{\mathrm{rev}}_{U,V}=c_{V,U}^{-1}$ in the
second case.
\end{proof}

\begin{corollary}[Finite criterion for braided equivalence]
\label{cor:finite-braided-equivalence}
Let $\mathcal C$ and $\mathcal D$ be braided fusion categories, and
let $X\in\mathcal C$ and $Y\in\mathcal D$ be simple self-dual objects
with $X\subset X^2$ and $Y\subset Y^2$. Suppose that $m\geq3$ and
that the following conditions hold:
\begin{enumerate}
\item[(i)] Every simple object of $\mathcal C$ occurs in $X^m$, and
every simple object of $\mathcal D$ occurs in $Y^m$.
\item[(ii)] The braid group actions on $X^n$ and $Y^n$ generate
$A_n(X)$ and $A_n(Y)$ for $2\leq n\leq m+1$.
\item[(iii)] $X$ has the bimodule spanning property in degree $m$.
\item[(iv)] There is a labelled isomorphism
$\phi_n:A_n(X)\to A_n(Y)$, $0\leq n\leq m$, of two-sided towers,
with $\phi_2(c_{X,X})=c_{Y,Y}$.
\end{enumerate}
Then there is a braided equivalence $F:\mathcal C\to\mathcal D$
with $F(X)\cong Y$, inducing the bijection of simple classes
determined by the labelling in~(iv).
Such an equivalence is unique up to monoidal natural isomorphism.
\end{corollary}

\begin{proof}
For $Z=X,Y$, condition~(i) and $Z\subset Z^2$ imply
$\Sigma_{m+2}(Z)=\Sigma_m(Z)$. Applying
Corollary~\ref{cor:finite-braid-generation} with $N=m+2$, we see
from~(ii) that both objects are braid-generating. In particular, their
tensor squares are multiplicity-free and their towers are generated
in degree two. Condition~(i) also gives
$\Sigma_{m+1}(Z)=\Sigma_m(Z)$. Corollary~\ref{thm:generator-propagation}
therefore extends the labelled isomorphism in~(iv) to the full
two-sided towers. Compatibility with the tensor embeddings and
$\phi_2(c_{X,X})=c_{Y,Y}$ give preservation of all elementary braid
operators.

The labelling preserves the unit idempotents in degree $2$, so
Corollary~\ref{cor:braided-tower-reconstruction} gives a braided
equivalence $\langle X^2\rangle\simeq\langle Y^2\rangle$.
The generator idempotents are also preserved, and
Remark~\ref{rem:generator-marking} gives $F(X)\cong Y$.
Since $X\subset X^2$ and $X^m$ contains every simple object,
$\langle X^2\rangle=\mathcal C$; similarly,
$\langle Y^2\rangle=\mathcal D$. Every simple object occurs in
sufficiently large even powers, so the reconstructed equivalence
induces the prescribed labelling. Finally, the composite of one
such equivalence with a quasi-inverse of another is a braided
autoequivalence fixing the generator. It is monoidally naturally
isomorphic to the identity by
Corollary~\ref{cor:braided-autoequivalence-fixing-generator}.
\end{proof}

\section{Braided autoequivalences of categories of type \texorpdfstring{$G_2$}{G2}}
\label{sect:quantum-centralizer-new-parts}

As an application of Section~\ref{sect: finite reconstruction}, we give an alternative
proof of Edie-Michell's description of the groups of braided
autoequivalences of the quantum group fusion categories
$\mathcal C(G_2,k)$ \cite[Theorem~1.1]{EM22}.
His proof uses the planar algebra presentation arising from
Kuperberg's spider for $G_2$ \cite{Kuperberg} and relies on the
work of Ostrik and Snyder on its specialization at roots of unity
(see~\cite[Remark~1.2 and \S6]{EM22}).
For $k=3,4$ he also uses the classification of Morrison, Peters and
Snyder~\cite[Theorem~B]{MPS} in the proofs of~\cite[Lemmas~6.3 and~6.4]{EM22}.
Our approach uses instead the two-sided endomorphism towers
of the fundamental object, drawing on Gannon's classification
of automorphisms of affine fusion rings~\cite{Gannon} and the
recent results of Martirosyan and Wenzl on braid group
representations in categories of type $G_2$ \cite{MW26}.

We work over $\mathbb C$ throughout this section.
Let $\mathfrak g$ be the simple Lie algebra of type $G_2$.
Its root system lies in the plane perpendicular to
$\varepsilon_1+\varepsilon_2+\varepsilon_3$, where
$\varepsilon_1,\varepsilon_2,\varepsilon_3$ form an orthonormal basis
of $\mathbb R^3$. The short and long roots are
\[
\begin{aligned}
\Phi_{\mathrm{short}}
 &=\{\varepsilon_i-\varepsilon_j:i\ne j\},\\
\Phi_{\mathrm{long}}
 &=\{\pm(2\varepsilon_i-\varepsilon_j-\varepsilon_s):
       \{i,j,s\}=\{1,2,3\}\}.
\end{aligned}
\]
The simple roots in Bourbaki's numbering and the corresponding
fundamental weights are
\[
\begin{aligned}
\alpha_1&=\varepsilon_1-\varepsilon_2,
&\alpha_2&=-\varepsilon_1+2\varepsilon_2-\varepsilon_3,\\
\omega_1&=\varepsilon_1-\varepsilon_3,
&\omega_2&=\varepsilon_1+\varepsilon_2-2\varepsilon_3.
\end{aligned}
\]
The fundamental representations have dimensions $7$ and $14$,
respectively. The Weyl vector is $\rho=\omega_1+\omega_2$,
the highest root is $\vartheta=\omega_2=3\alpha_1+2\alpha_2$,
and the dual Coxeter number is $h^\vee=4$.

Let $(\, ,\,)$ be one third of the Euclidean form on $\mathbb R^3$,
so that long roots have squared length $2$.
For a root $\alpha$, write $\alpha^\vee=2\alpha/(\alpha,\alpha)$.
In particular, $\vartheta^\vee=\vartheta=\alpha_1^\vee+2\alpha_2^\vee$.
For the quantum group we use the integral bilinear form
$\langle\, ,\,\rangle=3(\, ,\,)$, in which short roots have
squared length $2$.
At positive integral level $k$ put
\[
q=\exp\!\left(\frac{\pi i}{3(k+4)}\right),
\qquad x=q^2.
\]
Let $\mathcal C(G_2,k)$ be the quotient of the category of
tilting modules over $U_q(\mathfrak g)$ by the ideal of
negligible morphisms~\cite{AP}.
It is a unitary non-degenerate braided fusion category
\cite{Wenzl,Sawin}.  
Its simple objects $X_\lambda$ are indexed by the weights
in the alcove \cite[\S7]{AS14}
\[
P_+^k=\{a\omega_1+b\omega_2:a,b\in\mathbb Z_{\geq0},
\ (a\omega_1+b\omega_2,\vartheta)\leq k\}
=\{a\omega_1+b\omega_2:a,b\in\mathbb Z_{\geq0},\ a+2b\leq k\}.
\]
The longest element of the Weyl group is $-\operatorname{id}$,
so all simple objects are self-dual.
The twist on $X_\lambda$, for $\lambda=a\omega_1+b\omega_2$, is
\begin{equation}\label{eq:G2-twists}
\theta_\lambda
=q^{\langle\lambda,\lambda+2\rho\rangle}
=x^{a^2+3ab+3b^2+5a+9b}.
\end{equation}
Our category $\mathcal C(G_2,k)$ is of type $G_{2,3k}$
in the terminology of Martirosyan and Wenzl~\cite[\S1.4]{MW26}.

Put $X=X_{\omega_1}$. By~\cite[\S\S1.3--1.4]{MW26}, for
$\lambda=a\omega_1+b\omega_2$ and $\mu\in P_+^k$ we have
\begin{equation}\label{eq:G2-fusion}
[X_\lambda\otimes X:X_\mu]=
\begin{cases}
1,&\mu-\lambda\in\Phi_{\mathrm{short}},\\
1,&\mu=\lambda,\ a>0,\\
0,&\text{otherwise}.
\end{cases}
\end{equation}
In particular, tensoring with $X$ is multiplicity-free.
Since $\omega_1$ and $\omega_2-\omega_1$ are short roots,
every weight $a\omega_1+b\omega_2\in P_+^k$ can be reached
from $0$ in $a+2b$ steps within the alcove.
Thus $X$ generates $\mathcal C(G_2,k)$. 
Moreover, $X$ occurs
in $X^2$, so $\langle X^2\rangle=\mathcal C(G_2,k)$.

By~\cite[Theorem~5.5]{MW26}, the object $X$ is braid-generating.
It follows from
Corollary~\ref{cor:braided-autoequivalence-fixing-generator}
that the natural homomorphism
\[
\operatorname{Aut}^{\mathrm{br}}(\mathcal C(G_2,k))
\longrightarrow
\operatorname{Aut}_{\mathrm{based}}(K_0(\mathcal C(G_2,k)))
\]
is injective.

By Gannon's classification~\cite[Theorem~3.G2]{Gannon},
the group on the right is trivial except at levels $3$ and $4$,
where it is cyclic of order $3$ and $2$, respectively.
In our numbering of the fundamental weights, its generators
are the permutations
\[
\pi_3=(\omega_1\ \omega_2\ 3\omega_1),\qquad
\pi_4=(\omega_1\ 2\omega_2)(\omega_2\ 4\omega_1).
\]
Since $X$ generates $\mathcal C(G_2,k)$ and occurs in $X^2$,
every tensor automorphism of the identity functor is trivial:
its scalar $\zeta$ on $X$ satisfies $\zeta^2=\zeta$,
so $\zeta=1$. Hence the twist is unique and is preserved
by every braided autoequivalence. At level $3$, the twists of the three
objects permuted by $\pi_3$ are, by~\eqref{eq:G2-twists},
\[
\theta_{\omega_1}=e^{4\pi i/7},\qquad
\theta_{\omega_2}=e^{8\pi i/7},\qquad
\theta_{3\omega_1}=e^{2\pi i/7}.
\]
Consequently, neither $\pi_3$ nor $\pi_3^{-1}$ is induced
by a braided autoequivalence, and we obtain
\[
\operatorname{Aut}^{\mathrm{br}}(\mathcal C(G_2,k))=1
\quad\text{for }k\ne4.
\]
We will show that $\pi_4$ is induced by a braided
autoequivalence of $\mathcal C(G_2,4)$.

From now on let $\mathcal C=\mathcal C(G_2,4)$,
so that $q=e^{\pi i/24}$ and $x=e^{2\pi i/24}$.
Write $\theta_\lambda=x^{h_\lambda}$, where
$0\leq h_\lambda<24$, and put $m_n(\lambda)=[X^n:X_\lambda]$.
The twist exponents and tensor product rules obtained from
\eqref{eq:G2-twists} and~\eqref{eq:G2-fusion} are collected
in Table~\ref{tab:G2-level-four}.

\begin{table}[ht]
\centering
\caption{Simple objects and tensor products with $X$ in
$\mathcal C(G_2,4)$}
\label{tab:G2-level-four}
\[
\begin{array}{cclcc}
\lambda & h_\lambda
 & \textnormal{Highest weights in }X_\lambda\otimes X
 & m_3(\lambda) & m_4(\lambda)\\ \hline
0 & 0 & \omega_1 & 1 & 4\\
\omega_1 & 6 & 0,\omega_1,2\omega_1,\omega_2 & 4 & 10\\
2\omega_1 & 14 &
 \omega_1,2\omega_1,3\omega_1,\omega_2,\omega_1+\omega_2
 & 3 & 12\\
3\omega_1 & 0 &
 2\omega_1,3\omega_1,4\omega_1,\omega_1+\omega_2,
 2\omega_1+\omega_2 & 1 & 6\\
4\omega_1 & 12 &
 3\omega_1,4\omega_1,2\omega_1+\omega_2 & 0 & 1\\
\omega_2 & 12 &
 \omega_1,2\omega_1,\omega_1+\omega_2 & 2 & 9\\
\omega_1+\omega_2 & 21 &
 2\omega_1,3\omega_1,\omega_2,\omega_1+\omega_2,
 2\omega_1+\omega_2,2\omega_2 & 2 & 8\\
2\omega_1+\omega_2 & 8 &
 3\omega_1,4\omega_1,\omega_1+\omega_2,
 2\omega_1+\omega_2,2\omega_2 & 0 & 3\\
2\omega_2 & 6 &
 \omega_1+\omega_2,2\omega_1+\omega_2 & 0 & 2
\end{array}
\]
\end{table}

Put $Y=X_{2\omega_2}$ and $\pi=\pi_4$. Since $\pi$ preserves
the fusion rules, we have
$[Y^n:X_{\pi(\lambda)}]=m_n(\lambda)$ for all $n$.
In particular, every simple object occurs in both $X^4$ and $Y^4$.
It also follows from the table that $\pi$ preserves the twists.

\begin{lemma}\label{lem:G2-tower-comparison}
The objects $X$ and $Y$ are braid-generating, and there is a
labelled isomorphism of their two-sided endomorphism towers
through degree $4$ preserving the elementary braid operators
and inducing the permutation $\pi$ on simple classes.
\end{lemma}

\begin{proof}
By relabelling the simple objects of $\mathcal C$ using $\pi$,
we obtain a category of type $G_{2,12}$ in the sense of
Martirosyan and Wenzl, with distinguished generator $Y$.
Hence both $X$ and $Y$ are braid-generating
by~\cite[Theorem~5.5]{MW26}.

We have
\[
X^2\cong\mathbf1\oplus X\oplus X_{\omega_2}\oplus X_{2\omega_1},
\qquad
Y^2\cong\mathbf1\oplus Y\oplus X_{4\omega_1}\oplus X_{2\omega_1}.
\]
Since $\pi$ preserves the fusion rules and twists,
it also preserves the $S$-matrix by the balancing equation.
By Bantay's trace formula~\cite[Eq.~(3)]{Bantay97}
(see also~\cite[Proposition~2.3]{GR17}),
the braiding eigenvalues on corresponding summands
of $X^2$ and $Y^2$ coincide.
In particular, the eigenvalue on $X_{2\omega_1}$ is the same
in both tensor squares. In $X^2$ it equals
$q^{\langle\omega_1,\omega_1\rangle}=x$ by the action of
the quantum group braiding on the tensor square of
a highest weight vector.

By~\cite[Lemma~6.2]{MW26}, the braid group representations
in degrees $n\leq4$ are therefore identified by algebra
isomorphisms $\phi_n:A_n(X)\to A_n(Y)$ satisfying
\[
\phi_n(\rho_n^X(\beta))=\rho_n^Y(\beta),
\qquad \beta\in\mathbb C[B_n].
\]
Since the braid images generate the endomorphism algebras,
compatibility with $R$ and $L$ follows from compatibility
with the standard embeddings of braid groups.

In degree $4$, the multiplicities in
Table~\ref{tab:G2-level-four} are pairwise distinct, so
$\phi_4$ identifies the blocks indexed by $\lambda$ and
$\pi(\lambda)$. In degrees $2$ and $3$, the corresponding
blocks are distinguished by the spectra of the first elementary
braid operator, obtained from~\cite[Proposition~3.9]{MW26}
and the tensor product rules in the table.
Thus the tower isomorphism is labelled.
\end{proof}


For the remainder of this section write $A_n=A_n(X)$ and
$\Sigma_n=\Sigma_n(X)$, and use the notation of \S\ref{subsect:generator-propagation}.
Identifying simple classes with their highest weights,
we obtain from Table~\ref{tab:G2-level-four}
\[
\begin{aligned}
\Sigma_2&=\{0,\omega_1,2\omega_1,\omega_2\},\\
\Sigma_3&=\Sigma_2\cup\{3\omega_1,\omega_1+\omega_2\},\\
\Sigma_4&=\Sigma_3\cup\{4\omega_1,2\omega_1+\omega_2,2\omega_2\}
=P_+^4.
\end{aligned}
\]

\begin{lemma}\label{lem:G2-generator-span}
Condition~\eqref{eq:generator-ideal-span} holds in degree $4$.
\end{lemma}

\begin{proof}
Recall that $u:X\to X^2$ and $v:X^2\to X$ satisfy
$vu=1_X$ and $uv=e_X$, and that $J_n=1_{X^{n-1}}\otimes u$.
Since $\mathcal C$ is unitary by~\cite{Wenzl}, we may choose
$v=u^*$, where $*$ denotes the adjoint of a morphism.
By Lemma~\ref{lem:generator-ideal-span}, it suffices to prove that
\[
\operatorname{Hom}(X^3,X^4)=R(A_3)J_3A_3,
\]
the reverse identity following by taking adjoints.

Since tensoring with $X$ is multiplicity-free,
$\operatorname{Hom}(X^3,X^4)$ is a direct sum of pairwise
nonisomorphic simple $A_3$-bimodules indexed by 
\[
\mathcal E =
\{(V,T)\in\Sigma_3\times\Sigma_3:T\subset V\otimes X\}.
\]
It therefore suffices to show that $J_3$ has a nonzero
component in every such summand.

For $(V,T)\in\mathcal E$, it suffices to find $U\in\Sigma_2$
and isometric inclusions $i_V:V\to U\otimes X$ and
$i_T:T\to U\otimes X$ such that
\[
f_{V,T}=i_T^*(1_U\otimes v)(i_V\otimes1_X)\ne0.
\]
Indeed, upon embedding $U$ isometrically into $X^2$,
the morphism $f_{V,T}^*$ is a corresponding component of $J_3$.

By rigidity and the one-dimensionality of $\operatorname{Hom}(X,X^2)$,
we have $(v\otimes1_X)(1_X\otimes b_X)=\kappa u$
for some $\kappa\ne0$. 
Consequently,
\[
(f_{V,T}\otimes1_X)(1_V\otimes b_X)
=(i_T^*\otimes1_X)
(1_U\otimes(v\otimes1_X)(1_X\otimes b_X))i_V
=\kappa f_{T,V}^*.
\]
Since the left-hand side is the image of $f_{V,T}$ under
the rigidity isomorphism
$\operatorname{Hom}(V\otimes X,T)\cong
\operatorname{Hom}(V,T\otimes X)$,
we have $f_{V,T}\ne0$ if and only if $f_{T,V}\ne0$.

Since $X$ is self-dual, the set $\mathcal E$ is symmetric.
Interchanging $V$ and $T$ if necessary, we may assume that
$V$ is no farther from the tensor unit than $T$ in the
fusion graph of $X$.
For $T=X_{2\omega_1}$ or $X_{\omega_2}$ take $U=X$.
For $T=X_{3\omega_1}$ or $X_{\omega_1+\omega_2}$ take
$U=X_{2\omega_1}$. By Table~\ref{tab:G2-level-four},
both $V$ and $T$ occur in $U\otimes X$ in each case.

In both cases, $U\in\Sigma_{r-1}\setminus\Sigma_{r-2}$
and $T\in\Sigma_r\setminus\Sigma_{r-1}$ for some $r$,
and the highest weight of $T$ is obtained from that of $U$
by adding $\omega_1$ or $\omega_2-\omega_1$.
Under these conditions,
\cite[Lemma~5.4 and \S5.2]{MW26} asserts that the projection
$1_U\otimes e_X$ acting on $\operatorname{Hom}(T,U\otimes X^2)$
has nonzero diagonal entries in the path basis.

For an isometric inclusion $j:T\to V\otimes X$,
the diagonal entry corresponding to the path
$U\to V\to T$ is
\[
j^*(i_V^*\otimes1_X)(1_U\otimes e_X)
(i_V\otimes1_X)j
=(f_{V,T}j)^*(f_{V,T}j).
\]
Consequently, $f_{V,T}\ne0$.

The remaining pairs are $(X,X)$ and $(\mathbf1,X)$.
For the first take $U=\mathbf1$, so that $f_{X,X}=v$.
For the second take $U=X$, $i_X=u$ and $i_{\mathbf1}$
proportional to $b_X$. By rigidity,
$(1_X\otimes v)(b_X\otimes1_X)$ is a nonzero multiple
of $u$, so $f_{\mathbf1,X}\ne0$.
\end{proof}

\begin{lemma}\label{lem:G2-bimodule-span}
The object $X$ has the bimodule spanning property in degree $4$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:G2-generator-span}, it remains to establish
condition~\eqref{eq:generator-algebra-span} in degree $4$.
Recall that $p_X$ and $e_X$ are the idempotents projecting
onto the summands $\mathbf{1}$ and $X$ of $X^2$, respectively,
and that $p_n=1_{X^{n-1}}\otimes p_X$ and
$e_n=1_{X^{n-1}}\otimes e_X$. Put
\[
W_n=R(A_{n-1})L(A_{n-1})R(A_{n-1}),\qquad
Q_n=A_ne_{n-1}A_n.
\]
By~\cite[Proposition~3.9]{MW26}, the eigenvalues of $c_{X,X}$
on the constituents $\mathbf1$, $X$, $X_{\omega_2}$ and
$X_{2\omega_1}$ of $X^2$ are $x^{-6}$, $-x^{-3}$, $-1$
and $x$, respectively.

For $n\geq3$, the idempotent $e_{n-1}$ projects onto a copy
of $X^{n-1}$ in $X^n$, so $Q_n$ is the sum of the matrix
blocks of $A_n$ indexed by $\Sigma_{n-1}$.
Since $\Sigma_{n-2}\subseteq\Sigma_{n-1}$, we have
$p_{n-1},e_{n-1}\in Q_n$. These are the spectral idempotents
of $\sigma_{n-1}$ corresponding to the eigenvalues
$x^{-6}$ and $-x^{-3}$, respectively. Hence
$(\sigma_{n-1}-x)(\sigma_{n-1}+1)\in Q_n$.
By braid conjugacy, the images of all elementary braid operators
in $A_n/Q_n$ satisfy the quadratic Hecke relation
$(\sigma_i-x)(\sigma_i+1)=0$.

By braid generation, $A_n/Q_n$ is a quotient of the Hecke
algebra $\mathcal H_n$, with the image of $\mathcal H_{n-1}$
coinciding with that of $R(A_{n-1})$.
Since $1,\sigma_{n-1}\in L(A_{n-1})$, the usual spanning relation
$\mathcal H_n=\mathcal H_{n-1}
+\mathcal H_{n-1}\sigma_{n-1}\mathcal H_{n-1}$
implies that $W_n$ spans the new part $A_n/Q_n$, i.e.,
\[
A_n=W_n+Q_n.
\]

Thus spanning of the new part holds in degrees $3$ and $4$.
By Lemma~\ref{lem:G2-generator-span}, generator-ideal spanning
holds in degree $4$. Proposition~\ref{prop:generator-spans-propagate}(ii),
applied with $m=3$, now gives algebra spanning in degree $4$, as required.
\end{proof}

We have thus recovered the following result of
Edie-Michell~\cite[Theorem~1.1]{EM22}.

\begin{theorem}\label{thm:G2-autoequivalences}
For every positive integer $k$,
\[
\operatorname{Aut}^{\mathrm{br}}(\mathcal C(G_2,k))
\cong
\begin{cases}
\mathbb Z/2\mathbb Z,&k=4,\\
1,&k\ne4.
\end{cases}
\]
\end{theorem}

\begin{proof}
We have already established the assertion for $k\ne4$ and
shown that at level $4$ the group has order at most $2$.
By Table~\ref{tab:G2-level-four} and
Lemmas~\ref{lem:G2-tower-comparison}
and~\ref{lem:G2-bimodule-span}, the objects $X$ and $Y$
satisfy the hypotheses of
Corollary~\ref{cor:finite-braided-equivalence} with $m=4$.
Hence there is a braided autoequivalence of $\mathcal C(G_2,4)$
inducing $\pi_4$.
\end{proof}


\section{The category \texorpdfstring{$\mathcal{C}(F_4,4)$}{C(F4,4)}}
\label{sect: F4 category}

Let $\Bbbk_0$ be the algebraic closure of $\mathbb Q$ in $\Bbbk$ and
fix a primitive $52$nd root of unity $q\in\Bbbk_0$.
Since the divided-power quantum group and its ribbon structure
are defined over $\Bbbk_0$, the tilting-module construction below
can be carried out over this field.
The construction is compatible with extension of scalars:
tilting modules and the radicals of the quantum trace pairings
defining negligible morphisms are preserved, and the simple
objects of the quotient are indexed by the same highest weights.

We choose an embedding $\Bbbk_0\hookrightarrow\mathbb C$
taking $q$ to $\exp(\pi i/26)$. We work over $\mathbb C$ through
Corollary~\ref{cor:F4-Morrison} and return to $\Bbbk$ in
Corollary~\ref{cor:F4-braiding-reversal}.
We use the notation $\mathcal C(F_4,4)$ over all three fields.

\subsection{Construction and notation}
\label{subsect: F4 quantum group category}

Let $\mathfrak g=\mathfrak f_4$ be the complex simple Lie algebra of type
$F_4$. Let $\varepsilon_1,\ldots,\varepsilon_4$ be an orthonormal
basis in $\mathbb R^4$. For the Euclidean form
$(\, ,\,)$ the long roots have squared length $2$ and the short roots
have squared length $1$. They are
\[
\begin{aligned}
\Phi_{\mathrm{long}}
 &=\{\pm\varepsilon_i\pm\varepsilon_j:1\leq i<j\leq4\},\\
\Phi_{\mathrm{short}}
 &=\{\pm\varepsilon_i:1\leq i\leq4\}
   \cup\bigl\{\tfrac12(\pm\varepsilon_1\pm\varepsilon_2
                   \pm\varepsilon_3\pm\varepsilon_4)\bigr\}.
\end{aligned}
\]
The signs are independent, giving $24$ roots of each length.
The simple roots in Bourbaki's numbering~\cite[Plate~VIII]{Bourbaki}
and their Dynkin diagram are
\[
\begin{aligned}
\alpha_1&=\varepsilon_2-\varepsilon_3, & \alpha_2&=\varepsilon_3-\varepsilon_4,\\
\alpha_3&=\varepsilon_4, & \alpha_4&=\tfrac12(\varepsilon_1-\varepsilon_2
                                      -\varepsilon_3-\varepsilon_4).
\end{aligned}
\qquad
\begin{tikzpicture}[baseline=-.45ex,x=9mm,y=8mm,line width=.65pt]
  \draw (0,0)--(1,0) (2,0)--(3,0);
  \draw (1,.052)--(2,.052) (1,-.052)--(2,-.052);
  \draw (1.40,.145)--(1.63,0)--(1.40,-.145);
  \foreach \x/\i in {0/1,1/2,2/3,3/4}{
    \draw[fill=white] (\x,0) circle[radius=1.8pt];
    \node[below=4pt,inner sep=0pt] at (\x,0) {$\scriptstyle\i$};
  }
\end{tikzpicture}
\]
Write $\alpha^\vee=2\alpha/(\alpha,\alpha)$. The fundamental weights are
defined by $(\omega_i,\alpha_j^\vee)=\delta_{ij}$. In the above basis
they have coordinates
\[
\begin{aligned}
\omega_1&=(1,1,0,0), & \omega_2&=(2,1,1,0),\\
\omega_3&=\tfrac12(3,1,1,1), & \omega_4&=(1,0,0,0).
\end{aligned}
\]

Let $Q=\mathbb Z\Phi$ and $Q^\vee=\mathbb Z\Phi^\vee$ be the root and
coroot lattices. The weight lattice $P$ consists of the vectors pairing
integrally with all coroots. The Cartan matrix has determinant $1$, so
$P=Q$. Explicitly,
\[
P=Q=\mathbb Z^4+\tfrac12\mathbb Z(\varepsilon_1+\varepsilon_2+
  \varepsilon_3+\varepsilon_4),\qquad
Q^\vee=\bigl\{m\in\mathbb Z^4:\textstyle\sum_i m_i\in2\mathbb Z\bigr\}.
\]
Indeed, the coordinate roots and a half-sum generate $Q$. The long roots
generate the even-sum lattice, which contains the doubles of all short
roots. Hence $[P:Q^\vee]=[P:\mathbb Z^4][\mathbb Z^4:Q^\vee]=2\cdot2=4$.

Let $\Phi^+$ be the set of $24$ positive roots for this choice of simple
roots. The Weyl vector is $\rho=\frac12\sum_{\alpha\in\Phi^+}\alpha
=\sum_{i=1}^4\omega_i=\tfrac12(11,5,3,1)$. The highest root is
$\vartheta=\omega_1=\varepsilon_1+\varepsilon_2$. Since it is long,
$\vartheta^\vee=\vartheta$, with expansions
\[
\vartheta=2\alpha_1+3\alpha_2+4\alpha_3+2\alpha_4,\qquad
\vartheta^\vee=2\alpha_1^\vee+3\alpha_2^\vee+2\alpha_3^\vee+\alpha_4^\vee.
\]
The root system has rank $4$ and dual Coxeter number
$h^\vee=1+(\rho,\vartheta^\vee)=9$.
Its Weyl group
$W=W(F_4)$ has order $1152$.
Write $V_\lambda$ for the classical irreducible representation of highest
weight $\lambda$. Then $V_{\omega_1}$ is the adjoint representation, of
dimension $\dim\mathfrak g=4+2|\Phi^+|=52$, and $V_{\omega_4}$ is the
$26$-dimensional fundamental representation.

For the quantum group we use the integral bilinear form
$\langle\lambda,\mu\rangle=2(\lambda,\mu)$, in which short roots have
squared length $2$. The symmetrizing integers are $(2,2,1,1)$, so
$q_i=q^{\langle\alpha_i,\alpha_i\rangle/2}$ equals $q^2$ for $i=1,2$
and $q$ for $i=3,4$. At positive integral level $k$ the parameter is
$q=\exp(\pi i/[2(k+h^\vee)])$. We take $k=4$, with shifted level
$k+h^\vee=13$, and put
\[
q=\exp(\pi i/26),\qquad x=q^2=\exp(2\pi i/26).
\]
Thus $x$ has order $26$.

Let $U_q(\mathfrak g)$ be the specialization of Lusztig's
divided-power form of the Drinfeld--Jimbo quantum
group~\cite[Chapter~31]{Lusztig}, and let $\mathcal T_q$ be its
category of finite-dimensional type-one tilting modules (see~\cite[\S2.1]{AS14}).
The negligible morphisms with respect to the
standard ribbon quantum trace form a tensor ideal $\mathcal N_q$,
and the quotient
$\mathcal C=\mathcal C(F_4,4)=\mathcal T_q/\mathcal N_q$
is a non-degenerate braided fusion category
\cite{AP,Kirillov}.
By \cite{Wenzl}, $\mathcal C$ is unitary.

Let $P_+=\sum_{j=1}^4\mathbb Z_{\geq0}\omega_j$ be the set of
dominant integral weights. The simple objects of $\mathcal C$ are
the images $X_\lambda$ of the indecomposable tilting modules
$T_\lambda$ indexed by the weights in the alcove
\cite[\S3]{Kirillov}
\[
P_+^4=\{\lambda\in P_+:(\lambda+\rho,\vartheta)<13\}
=\{\lambda\in P_+:(\lambda,\vartheta)\leq4\}.
\]
For $\lambda=\sum_j a_j\omega_j$ the latter inequality reads
$2a_1+3a_2+2a_3+a_4\leq4$.
The twist on $X_\lambda$ is
\[
\theta_\lambda=q^{\langle\lambda,\lambda+2\rho\rangle}
=x^{(\lambda,\lambda+2\rho)}
=\exp\!\left(\frac{\pi i(\lambda,\lambda+2\rho)}{13}\right).
\]
Table~\ref{tab:F4-simple-labels} lists the sixteen weights
$\lambda_i$ in ascending lexicographic order of their Dynkin
coordinates. We write $X_i=X_{\lambda_i}$, so $X_0=\mathbf1$, and put
$\theta_i=\theta_{\lambda_i}=x^{h_i}$, where $h_i\in\{0,\ldots,25\}$
is the residue of $(\lambda_i,\lambda_i+2\rho)$ modulo $26$.
The pairing is integral since it equals
$(\lambda_i+\rho,\lambda_i+\rho)-(\rho,\rho)$ and every weight in $P$
has integral squared norm.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Simple objects and twists of $\mathcal C(F_4,4)$}
\label{tab:F4-simple-labels}
\smallskip
\begin{tabular}{@{}r@{\hspace{1.5em}}c@{\hspace{1.5em}}l@{\hspace{1.5em}}r@{}}
$i$ & Dynkin coordinates $(a_1,a_2,a_3,a_4)$ & Highest weight $\lambda_i$ & $h_i$\\
\hline
$0$  & $(0,0,0,0)$ & $0$ & $0$\\
$1$  & $(0,0,0,1)$ & $\omega_4$ & $12$\\
$2$  & $(0,0,0,2)$ & $2\omega_4$ & $0$\\
$3$  & $(0,0,0,3)$ & $3\omega_4$ & $16$\\
$4$  & $(0,0,0,4)$ & $4\omega_4$ & $8$\\
$5$  & $(0,0,1,0)$ & $\omega_3$ & $24$\\
$6$  & $(0,0,1,1)$ & $\omega_3+\omega_4$ & $13$\\
$7$  & $(0,0,1,2)$ & $\omega_3+2\omega_4$ & $4$\\
$8$  & $(0,0,2,0)$ & $2\omega_3$ & $2$\\
$9$  & $(0,1,0,0)$ & $\omega_2$ & $10$\\
$10$ & $(0,1,0,1)$ & $\omega_2+\omega_4$ & $0$\\
$11$ & $(1,0,0,0)$ & $\omega_1$ & $18$\\
$12$ & $(1,0,0,1)$ & $\omega_1+\omega_4$ & $6$\\
$13$ & $(1,0,0,2)$ & $\omega_1+2\omega_4$ & $22$\\
$14$ & $(1,0,1,0)$ & $\omega_1+\omega_3$ & $20$\\
$15$ & $(2,0,0,0)$ & $2\omega_1$ & $14$\\
\end{tabular}
\end{minipage}
\end{center}

The product of the reflections in the four orthogonal short
roots $\varepsilon_i$ is $-\operatorname{id}$, so the longest
element of $W$ is $w_0=-\operatorname{id}$. Hence
$X_\lambda^*\cong X_{-w_0\lambda}=X_\lambda$, i.e.,
all simple objects of $\mathcal C$ are self-dual.

\subsection{Symmetry of the modular data}
\label{subsect: F4 modular data}

Put $u_i=\lambda_i+\rho$ for the weights in Table~\ref{tab:F4-simple-labels}.
We normalize the $S$-matrix by
$S_{00}=1/\sqrt{\dim(\mathcal C)}$, where
$\dim(\mathcal C)=\sum_i\dim(X_i)^2$. The Kac--Peterson formula
\cite[\S3]{Kirillov}, \cite[Eq.~(2.1a)]{Gannon} gives
\begin{equation}\label{eq:F4-Kac-Peterson}
 S_{ij}=\frac{1}{338}\sum_{w\in W}\det(w)
 \exp\!\left(-\frac{2\pi i}{13}(w(u_i),u_j)\right).
\end{equation}
The denominator is $13^2\sqrt{[P:Q^\vee]}=338$ since the rank is $4$,
and the phase $i^{|\Phi^+|}=i^{24}$ is $1$. Each exponential is $x^{-2(w(u_i),u_j)}$,
an integral power of $x$ since $2(\, ,\,)$ is integral on $P$. Thus
$S_{ij}\in\mathbb Q(x)$. The normalized $S$-matrix is symmetric. 
Since $-\operatorname{id}\in W$ and $\det(-\operatorname{id})=1$,
the terms corresponding to $w$ and $-w$ in~\eqref{eq:F4-Kac-Peterson}
are complex conjugates. Hence $S_{ij}\in\mathbb R$.
The quantum dimensions and the fusion coefficients
$N_{ij}^t=[X_i\otimes X_j:X_t]$ are given by
\[
 \dim(X_i)=\frac{S_{0i}}{S_{00}},\qquad
 N_{ij}^t=\sum_{s=0}^{15}\frac{S_{is}S_{js}S_{ts}}{S_{0s}},
\]
where the second equality is Verlinde's formula for self-dual simples.

The ring $K_0(\mathcal C)$ is the level-4 affine fusion ring of type
$F_4$. By Gannon's classification
\cite[\S3.8, Theorem~3.F4]{Gannon}, the group of based ring
automorphisms of $K_0(\mathcal C)$ is cyclic of order $4$. In the
numbering of Table~\ref{tab:F4-simple-labels}, Gannon's generator $\gamma$
and the unique involution $\pi=\gamma^2$ are
\[
\begin{aligned}
 \gamma&=(1\;11\;15\;4)(9\;8\;3\;5)(14\;7\;12\;13),\\
 \pi&=(1\;15)(3\;9)(4\;11)(5\;8)(7\;13)(12\;14).
\end{aligned}
\]
Both fix $0,2,6,10$. Gannon identifies $\pi$ with the Galois permutation
associated to $x\mapsto x^5$.

\begin{proposition}\label{prop:F4-modular-symmetry}
The involution $\pi$ satisfies $S_{\pi(i),\pi(j)}=S_{ij}$ and
$\theta_{\pi(i)}=\theta_i^{-1}$. The identity is the only based ring
automorphism of $K_0(\mathcal C)$ preserving the twists, and $\pi$ is the
only one inverting them. 
In particular, a braided autoequivalence of $\mathcal C$ can only
induce the identity permutation of simple classes, and a
braid-reversing autoequivalence, if one exists, must induce $\pi$.
\end{proposition}

\begin{proof}
By Gannon's theorem, $\pi$ preserves the fusion coefficients and hence
the Frobenius--Perron dimensions. These are the quantum dimensions
for the standard positive ribbon structure of $\mathcal C$.
Table~\ref{tab:F4-simple-labels} gives $h_{\pi(i)}\equiv-h_i\pmod{26}$,
so $\theta_{\pi(i)}=\theta_i^{-1}$. In the balancing equation
\[
 S_{ij}=S_{00}\sum_t N_{ij}^t
 \frac{\theta_t}{\theta_i\theta_j}\dim(X_t),
\]
replacing $i,j,t$ by $\pi(i),\pi(j),\pi(t)$ therefore conjugates each
summand. Thus $S_{\pi(i),\pi(j)}=\overline{S_{ij}}=S_{ij}$.

The twist exponents along the orbit $1,11,15,4$ of $\gamma$ are
$12,18,14,8$, respectively. Thus a twist-preserving power of $\gamma$
fixes $1$, while a twist-inverting one sends $1$ to $15$. These conditions
single out the identity and $\gamma^2$, respectively.

A tensor equivalence induces a based ring isomorphism. It preserves the
canonical spherical structure in the pseudo-unitary case, since the
transported structure has positive dimensions~\cite[Proposition~8.23]{ENO}. For this
same spherical structure the reverse braiding gives the inverse twist.
The assertions about the induced permutations follow.
\end{proof}

\subsection{The tensor generators}
\label{subsect: F4 generator}

Set $X=X_1=X_{\omega_4}$. Let $M_{ij}=N_{1i}^j$ and
$m_n(i)=[X^n:X_i]$.

\begin{proposition}\label{prop:F4-generator-fusion}
For $\lambda_i=\sum_{r=1}^4 a_r\omega_r$, we have
\begin{equation}\label{eq:F4-short-root-fusion}
 M_{ij}=
 \begin{cases}
  1, & i\ne j,\ \lambda_j-\lambda_i\in\Phi_{\mathrm{short}},\\
  0, & i\ne j,\ \lambda_j-\lambda_i\notin\Phi_{\mathrm{short}},\\
  \mathbf 1_{a_3>0}+\mathbf 1_{a_4>0}, & i=j,
 \end{cases}
\end{equation}
where $\mathbf 1_{a_r>0}$ is $1$ if $a_r>0$ and $0$ otherwise.
\end{proposition}

\begin{proof}
Since $\omega_4$ is the highest short root, the classical tensor
product rule for quasi-minuscule representations
\cite[Corollary~7.3]{Stembridge01} gives
\[
 V_{\omega_4}\otimes V_{\lambda_i}
 \cong V_{\lambda_i}^{\oplus m}
 \oplus
 \bigoplus_{\substack{\beta\in\Phi_{\mathrm{short}}\\
                     \lambda_i+\beta\in P_+}}
 V_{\lambda_i+\beta},
\]
where $m=\mathbf 1_{a_3>0}+\mathbf 1_{a_4>0}$.

Since $(\lambda_i,\vartheta)\leq4$ and
$(\beta,\vartheta)\leq1$ for every short root $\beta$,
all highest weights occurring in this decomposition belong
to the closed alcove.
The orbit of a weight in $P_+^4$ under the shifted affine
Weyl group action meets the closed alcove only at that weight.
Hence, by the Kac--Walton formula~\cite[Eq.~(2.4)]{Gannon},
the fusion multiplicities coincide with the classical tensor
product multiplicities for weights in $P_+^4$.
\end{proof}

Table~\ref{tab:F4-generator-fusion} follows from~\eqref{eq:F4-short-root-fusion}.
Row $i$ lists the indices of the constituents of $X\otimes X_i$ in the
numbering of Table~\ref{tab:F4-simple-labels}. A superscript $[2]$ denotes
multiplicity $2$. All other listed constituents have multiplicity $1$.
The last two columns follow from $m_0(i)=\delta_{0i}$ and
$m_{n+1}(j)=\sum_i m_n(i)M_{ij}$.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Tensor products with $X$ and multiplicities in $X^3$ and $X^4$}
\label{tab:F4-generator-fusion}
\smallskip
\begin{tabular}{@{}r@{\hspace{1.8em}}l@{\hspace{1.8em}}r@{\hspace{1.5em}}r@{}}
$i$ & Constituents of $X\otimes X_i$ & $m_3(i)$ & $m_4(i)$\\
\hline
$0$ & $1$ & $1$ & $5$\\
$1$ & $0,1,2,5,11$ & $5$ & $15$\\
$2$ & $1,2,3,5,6,12$ & $3$ & $18$\\
$3$ & $2,3,4,6,7,13$ & $1$ & $6$\\
$4$ & $3,4,7$ & $0$ & $1$\\
$5$ & $1,2,5,6,9,11,12$ & $4$ & $20$\\
$6$ & $2,3,5,6^{[2]},7,8,9,10,12,13,14$ & $2$ & $16$\\
$7$ & $3,4,6,7^{[2]},8,10,13$ & $0$ & $3$\\
$8$ & $6,7,8,10,14$ & $0$ & $2$\\
$9$ & $5,6,10,12,14$ & $1$ & $9$\\
$10$ & $6,7,8,9,10,13,14$ & $0$ & $3$\\
$11$ & $1,5,12$ & $2$ & $12$\\
$12$ & $2,5,6,9,11,12,13,14,15$ & $3$ & $15$\\
$13$ & $3,6,7,10,12,13,14$ & $0$ & $6$\\
$14$ & $6,8,9,10,12,13,14,15$ & $0$ & $6$\\
$15$ & $12,14$ & $0$ & $3$\\
\end{tabular}
\end{minipage}
\end{center}

Let $\mathcal D$ be a modular fusion category over $\mathbb C$.
Suppose that $X_i\mapsto Y_i$ is a bijection of simple classes
of $\mathcal C$ and $\mathcal D$ preserving the unit, the normalized
$S$-matrix and the twists. We do not assume that $\mathcal D$ is
unitary. The dimensions of corresponding simple objects agree,
and the fusion coefficients agree by Verlinde's formula.
In particular, all $Y_i$ are self-dual.
Put $Y=Y_1$. Then $[Y^n:Y_i]=m_n(i)$ for all $n\geq0$.

\begin{lemma}\label{lem:F4-generator-powers}
The tensor squares of $X$ and $Y$ are multiplicity-free, and each
object occurs in its own square with multiplicity $1$. Every simple
object of $\mathcal C$ occurs in $X^4$ and every simple object of
$\mathcal D$ occurs in $Y^4$. The multiplicities in $X^3$ and $Y^3$
are at most $5$.
\end{lemma}

\begin{proof}
Row $1$ of Table~\ref{tab:F4-generator-fusion} gives
$X^2\cong\mathbf1\oplus X_1\oplus X_2\oplus X_5\oplus X_{11}$.
Every entry in the $m_4$ column is positive, and the largest entry in
the $m_3$ column is $5$. The same assertions hold for $Y$.
\end{proof}

\subsection{Braiding eigenvalues}
\label{subsect: F4 endomorphism algebras}

Identifying simple classes with their indices, we have
$\Sigma_2(X)=\Sigma_2(Y)=\{0,1,2,5,11\}$. Denote this set by $\Sigma_2$.

\begin{lemma}\label{lem:F4-braiding-eigenvalues}
For $j\in\Sigma_2$, the eigenvalues of $c_{X,X}$ on $X_j\subset X^2$
and of $c_{Y,Y}$ on $Y_j\subset Y^2$ coincide. Their common
value $r_j=x^{\epsilon_j}$ is given by
\[
\begin{array}{@{}lccccc@{}}
 j & 0 & 1 & 2 & 5 & 11\\ \hline
 x^{\epsilon_j} & x^{14} & x^{20} & x & x^{13} & x^{10}
\end{array}
\]
\end{lemma}

\begin{proof}
By Bantay's trace formula~\cite[Eq.~(3)]{Bantay97}, the trace
of the braiding on each multiplicity space is determined by
the modular data. The formula was proved for unitary modular
categories by Giorgetti and Rehren~\cite[Proposition~2.3]{GR17}.
For arbitrary modular categories it follows from the results of
Barter, Jones and Tucker~\cite[\S4.2, Corollary~4.1 and Proposition~4.2]{BJT}.
Since $X^2$ and $Y^2$ are multiplicity-free, the braiding
eigenvalues on corresponding summands coincide.

It remains to compute the eigenvalues of $c_{X,X}$.
Recall that for the classical $26$-dimensional representation
$V=V_{\omega_4}$ we have
\[
 S^2V\cong\mathbf1\oplus V_{\omega_4}\oplus V_{2\omega_4},
 \qquad
 \bigwedge^2V\cong V_{\omega_3}\oplus V_{\omega_1}.
\]
For a generic quantum parameter $v$, the corresponding tensor
square is multiplicity-free with the same highest weights.
Denote by $r_j(v)$ the braiding eigenvalue on the summand
of highest weight $\lambda_j$. The balancing equation gives
\[
 r_j(v)^2=v^{2(\lambda_j,\lambda_j+2\rho)-48}.
\]
Hence $r_j(v)=\pm v^{(\lambda_j,\lambda_j+2\rho)-24}$.
Since the braiding specializes to the flip at $v=1$, the sign
is positive on the summands of $S^2V$ and negative on those
of $\bigwedge^2V$ (cf.\ the proof of
\cite[Corollary~2.22(3)]{LR97}).

All five highest weights lie in the alcove $P_+^4$, so the
corresponding summands remain simple and distinct upon
specialization to $v=q$. Thus
\[
 (r_0,r_1,r_2,r_5,r_{11})
 =(q^{-24},q^{-12},q^2,-1,-q^{-6}).
\]
Since $x=q^2$ and $x^{13}=-1$, these are the eigenvalues
in the statement.
\end{proof}

Since the five eigenvalues are distinct, $c_{X,X}$ and
$c_{Y,Y}$ generate $A_2(X)$ and $A_2(Y)$, respectively.
The unique algebra isomorphism
$\phi_2\colon A_2(X)\to A_2(Y)$ taking $c_{X,X}$ to
$c_{Y,Y}$ identifies the idempotents corresponding
to $X_j$ and $Y_j$ for every $j\in\Sigma_2$.
In particular, $\phi_2(p_X)=p_Y$ and $\phi_2(e_X)=e_Y$.


\section{Recognition of \texorpdfstring{$\mathcal C(F_4,4)$}{C(F4,4)} from its modular data}
\label{sect: tower comparison}

We retain the notation of \S\S\ref{subsect: F4 generator}--\ref{subsect: F4 endomorphism algebras}.
To prove that the bijection $X_i\mapsto Y_i$ is induced by a braided
equivalence, we verify the hypotheses of
Corollary~\ref{cor:finite-braided-equivalence} with $m=4$.
By Lemma~\ref{lem:F4-generator-powers}, it remains to prove braid
generation through degree $5$, compare the two-sided towers through
degree $4$ and establish the bimodule spanning property for $X$
in degree $4$.

For $Z=X$ put $Z_t=X_t$, and for $Z=Y$ put $Z_t=Y_t$.
Thus $Z_1=Z$.
Put $H_{n,t}=\operatorname{Hom}(Z_t,Z^n)$ and write
$H^X_{n,t}$ and $H^Y_{n,t}$ for these spaces on the two sides.
The braid actions on these spaces are induced by the homomorphisms
$\rho_n^Z:\mathbb C[B_n]\to A_n(Z)$, $Z=X,Y$, of \S\ref{subsect:braid-generation}.
The multiplicities $m_n(t)=\dim H_{n,t}$ and the fusion matrix
$M_{vt}=[Z\otimes Z_v:Z_t]$ are independent of the choice of $Z$.

Write $\Sigma_n$ for the common support of $X^n$ and $Y^n$
under the given labelling. Table~\ref{tab:F4-generator-fusion} gives
\[
\begin{aligned}
\Sigma_3&=\Sigma_2\cup\{3,6,9,12\},\\
\Sigma_4&=\Sigma_3\cup\{4,7,8,10,13,14,15\}=\{0,\ldots,15\}.
\end{aligned}
\]

Recall that $Z^2$ is multiplicity-free and that the eigenvalues
$x^{\epsilon_j}$ of the braiding on its constituents are given in
Lemma~\ref{lem:F4-braiding-eigenvalues}. In particular,
$A_2^{\mathrm{br}}=A_2$ on both sides.
By balancing, the full twist $(\sigma_1\cdots\sigma_{n-1})^n$
acts on $H_{n,t}$ by the scalar
$\theta_t\theta_1^{-n}=x^{h_t-12n}$, where $h_t$ is the twist
exponent of $X_t$ given in
Table~\ref{tab:F4-simple-labels}.

\subsection{The three-strand case}
\label{subsect: braid representations}

\begin{proposition}\label{prop:F4-three}
On each side the nonzero $H_{3,t}$ are irreducible and pairwise
nonisomorphic as $B_3$-modules. The modules $H^X_{3,t}$ and
$H^Y_{3,t}$ are isomorphic for each $t$, and the braid actions generate
$A_3(X)$ and $A_3(Y)$. There is a unique algebra isomorphism
$\phi_3:A_3(X)\to A_3(Y)$ taking each braid operator to the
corresponding braid operator on $Y^3$. It extends $\phi_2$
to an isomorphism of the labelled two-sided towers through degree $3$.
\end{proposition}

\begin{proof}
For $t\in \Sigma_3$ put $I_t=\{j\in \Sigma_2:M_{jt}>0\}$. 
By Table~\ref{tab:F4-generator-fusion}, the entries $M_{jt}$
for $j\in\Sigma_2$ are $0$ or $1$, so
\eqref{eq:braid-restriction} gives the simple spectrum
$\{x^{\epsilon_j}:j\in I_t\}$ of $\sigma_1$ on $H_{3,t}$.
Put $\Delta=\sigma_1\sigma_2\sigma_1$. 
The full twist $\Delta^2=(\sigma_1\sigma_2)^3$
acts on $H_{3,t}$ by the scalar $x^{f_t}$, where
$f_t\equiv h_t-10\pmod{26}$.

Suppose that $H_{3,t}$ has a nonzero proper $B_3$-invariant
subspace $V$. Since $\sigma_1$ has simple spectrum, $V$ is
a direct sum of eigenlines indexed by a nonempty proper
subset $I\subsetneq I_t$.
Since $\sigma_1$ and $\sigma_2$ are conjugate in $B_3$,
their restrictions to $V$ have equal determinants.
Taking determinants of the action of
$\Delta^2=(\sigma_1\sigma_2)^3$ on $V$, we obtain
\[
 x^{|I|f_t}=\det(\sigma_1|_V)^6
 =x^{6\sum_{j\in I}\epsilon_j}.
\]
Thus a necessary condition for the existence of such a
subspace is (cf.~\cite[Remark~2.11(4)]{TW})
\begin{equation}
\label{eq:F4-three-determinant}
 6\sum_{j\in I}\epsilon_j\equiv |I|f_t\pmod{26}.
\end{equation}
The last column below lists the nonempty proper subsets satisfying
this congruence. The full set satisfies it, so it suffices to check
singletons and pairs and take complements.
\[
\begin{array}{@{}clcl@{}}
 t & I_t & f_t & I \\ \hline
 0  & \{1\}          & 16 & \text{none} \\
 1  & \{0,1,2,5,11\} &  2 & \text{none} \\
 2  & \{1,2,5\}      & 16 & \{1\},\ \{2,5\} \\
 3  & \{2\}          &  6 & \text{none} \\
 5  & \{1,2,5,11\}   & 14 & \text{none} \\
 6  & \{2,5\}        &  3 & \text{none} \\
 9  & \{5\}          &  0 & \text{none} \\
 11 & \{1,5\}        &  8 & \text{none} \\
 12 & \{2,5,11\}     & 22 & \text{none}
\end{array}
\]
If $H_{3,2}$ were reducible, the table shows that it
would have a $2$-dimensional subquotient $V$ on which
$\sigma_1$ has eigenvalues $x,x^{13}$.
Neither $\{2\}$ nor $\{5\}$ satisfies
\eqref{eq:F4-three-determinant}, so $V$ is irreducible.
On $V$ we have $\Delta^2=x^{16}1_V$, so $\Delta$ is
diagonalizable.  If $\Delta$ acted
as a scalar, the actions of $\sigma_1$ and $\sigma_2$
would coincide and each eigenline would be invariant.
Thus $\Delta$ has opposite eigenvalues on $V$ and
$\det(\Delta|_V)=-x^{16}$. On the other hand, conjugacy
of the generators gives
$\det(\Delta|_V)=\det(\sigma_1|_V)^3
=x^{3(1+13)}=x^{16}$, a contradiction.

All nine modules are therefore irreducible on each side.
Since the spectra of $\sigma_1$ on these modules are
pairwise distinct, the modules are pairwise nonisomorphic.
By the Jacobson density theorem (see
\S\ref{subsect:braid-generation}),
$A_3^{\mathrm{br}}(Z)=A_3(Z)$ for $Z=X,Y$.
By Lemma~\ref{lem:F4-generator-powers}, these modules
have dimension at most $5$.
By the classification of Tuba and Wenzl~\cite[\S1.2, Theorem~2.9]{TW},
an irreducible complex $B_3$-module of dimension at most $5$
is determined up to isomorphism by the eigenvalues of
$\sigma_1$ and the scalar by which the full twist acts.
Indeed, put $D=\det(\sigma_1)$ and let $\delta$ be the full-twist
scalar. In dimensions $4$ and $5$ the additional parameter
in~\cite[Theorem~2.9]{TW} is a square root or a fifth root of
$D$, respectively. Its third or sixth power, respectively, is
$\delta$, so in either case the parameter is $\delta/D$.
For each $t\in\Sigma_3$, the modules $H^X_{3,t}$ and
$H^Y_{3,t}$ have the same spectrum of $\sigma_1$ and the
same full-twist scalar, and hence are isomorphic. Conjugating by an intertwiner
on each matched pair gives $\phi_3$ with
\begin{equation}
\label{eq:phirho}
\phi_3(\rho_3^X(b))=\rho_3^Y(b)
\end{equation}
 for every $b\in B_3$.
The intertwiners are unique up to scalar by Schur's lemma, and the
braid operators determine the algebra map by generation.

Since $c_{X,X}$ generates $A_2(X)$, equality \eqref{eq:phirho} for $b=\sigma_1$
gives $\phi_3R^X=R^Y\phi_2$, and that for $b=\sigma_2$ gives
$\phi_3L^X=L^Y\phi_2$. Together with the identity maps in degrees
$0$ and $1$, this gives the required labelled isomorphism.
\end{proof}

\subsection{Braid generation in all degrees}
\label{subsect: F4 all-degree generation}

By Corollary~\ref{cor:finite-braid-generation}, it remains
to establish braid generation in degrees $4$ and $5$.
We will use the representation theory of the BMW algebras
to prove irreducibility of the remaining braid group modules.

Recall that the Birman--Murakami--Wenzl (BMW) algebras were
introduced independently in~\cite{BW89} and~\cite{Mur87}.
We use the presentation and parameter conventions
of~\cite[Definition~1.1]{RS09}.
For $q,r\in\mathbb C^\times$ with $q^2\ne1$, the algebra
$D_n(q,r)$ is the quotient of the group algebra of $B_n$
whose generators $g_i$ satisfy the additional relations
\begin{align}
(g_i-q)(g_i+q^{-1})(g_i-r^{-1})&=0,\\
\mathsf{E}_ig_i=g_i\mathsf{E}_i&=r^{-1}\mathsf{E}_i,\\
\mathsf{E}_ig_j^{\pm1}\mathsf{E}_i&=r^{\pm1}\mathsf{E}_i \quad (|i-j|=1),
\end{align}
where $\mathsf{E}_i=1-(q-q^{-1})^{-1}(g_i-g_i^{-1})$.
These relations imply $\mathsf{E}_i^2=\delta \mathsf{E}_i$, where
$\delta=1+(r-r^{-1})/(q-q^{-1})$.
The quotient of $D_n(q,r)$ by the ideal generated by the
$\mathsf{E}_i$ is the Hecke algebra of type $A_{n-1}$.

In our application $q=\exp(\pi i/26)$, so that $x=q^2$.
We take $r=q^{-19}$ and normalize the braid generators
by $g_i=q^{-1}\sigma_i$.

\begin{lemma}\label{lem:F4-BMW-factorization}
Let $n\geq3$, $t\in\Sigma_n$, and let $U$ be a
$B_n$-subquotient of $H_{n,t}$. Suppose that the spectrum
of $\sigma_1$ on $U$ is contained in $\{x,-1,x^{10}\}$.
Then the normalized braid action on $U$ factors through
$D_n(q,q^{-19})$.
\end{lemma}

\begin{proof}
Since the generators of $B_n$ are conjugate, the spectral
condition holds for every $\sigma_i$. The normalized generators
$g_i=q^{-1}\sigma_i$ thus have eigenvalues among
$q,-q^{-1},r^{-1}$, where $r=q^{-19}$.

The BMW relations involve at most three consecutive strands.
By Proposition~\ref{prop:F4-three}, the action on any three
consecutive strands factors through the semisimple algebra $A_3$,
also on the subquotient $U$. The only possible simple constituents
are $H_{3,3}$, $H_{3,6}$, $H_{3,9}$ and $H_{3,12}$.
Indeed, the $x^{20}$-eigenspace of $\sigma_1$ on $H_{3,s}$
is isomorphic to $\operatorname{Hom}(Z_s,Z^2)$ and is
therefore nonzero precisely when $s\in\Sigma_2$.
Among these modules, only $H_{3,12}$ has the eigenvalue
$x^{10}$. On the others we have $\mathsf{E}_1=\mathsf{E}_2=0$, so it
suffices to verify the BMW relations on $H_{3,12}$.

On the $3$-dimensional irreducible module $H_{3,12}$,
the generators $\sigma_1$ and $\sigma_2$ have simple
spectrum $\{x,-1,x^{10}\}$. We have
\[
 \mathsf{E}_i=-\frac{\sigma_i^{-1}(\sigma_i-x)(\sigma_i+1)}{x-1}.
\]
Using the cubic relation, we obtain
\[
 \mathsf{E}_i\sigma_i
 =\mathsf{E}_i(\sigma_i-x^{10})+x^{10}\mathsf{E}_i
 =-\frac{\sigma_i^{-1}(\sigma_i-x)(\sigma_i+1)
 (\sigma_i-x^{10})}{x-1}+x^{10}\mathsf{E}_i
 =x^{10}\mathsf{E}_i.
\]
Similarly, $\sigma_i \mathsf{E}_i=x^{10}\mathsf{E}_i$.

Put $\Delta=\sigma_1\sigma_2\sigma_1$. 
Since $(\sigma_1\sigma_2)^3=\Delta^2=x^{22}1$,
$\det(\sigma_1\sigma_2)=x^{22}$ and
$\det(\Delta)=-x^{33}$, and neither $\sigma_1\sigma_2$
nor $\Delta$ is scalar by irreducibility, the eigenvalues
of $\sigma_1\sigma_2$ are the three distinct cube roots
of $x^{22}$, while those of $\Delta$ are
$x^{11},x^{11},-x^{11}$. Hence
$\operatorname{Tr}(\sigma_1\sigma_2)=0$ and
$\operatorname{Tr}(\Delta)=x^{11}$.

Since $\mathsf{E}_1$ has rank $1$, using the ordinary matrix
trace we obtain
\[
\begin{aligned}
 \mathsf{E}_1\sigma_2\mathsf{E}_1
 &=\operatorname{Tr}(\mathsf{E}_1\sigma_2)\mathsf{E}_1
 =-\frac{x^{-10}}{x-1}
 \operatorname{Tr}((\sigma_1-x)(\sigma_1+1)\sigma_2)\mathsf{E}_1\\
 &=-\frac{x^{-10}}{x-1}
 \bigl(\operatorname{Tr}(\Delta)
 +(1-x)\operatorname{Tr}(\sigma_1\sigma_2)
 -x\operatorname{Tr}(\sigma_2)\bigr)\mathsf{E}_1
 =x^{-9}\mathsf{E}_1.
\end{aligned}
\]
Similarly, using $(\sigma_2\sigma_1^2)^2=x^{22}1$,
we have
\[
 \mathsf{E}_1\sigma_2^{-1}\mathsf{E}_1
 =x^{-22}\mathsf{E}_1\sigma_1^2\sigma_2\sigma_1^2\mathsf{E}_1
 =x^{18}\mathsf{E}_1\sigma_2\mathsf{E}_1=x^9\mathsf{E}_1.
\]
Conjugation by $\Delta$ gives the relations with the
indices interchanged.
\end{proof}

\begin{lemma}\label{lem:F4-BMW-subquotient}
Suppose that $n\geq4$ and $A_{n-1}^{\mathrm{br}}=A_{n-1}$.
If $H_{n,t}$ is reducible for some
$t\in\Sigma_n\setminus\Sigma_{n-2}$, then it has a
nonzero irreducible subquotient whose normalized braid
action factors through $D_n(q,q^{-19})$.
\end{lemma}

\begin{proof}
Let $V$ be the $x^{20}$-eigenspace of $\sigma_1$ on
$H_{n,t}$. Since $x^{20}$ corresponds to the summand
$Z\subset Z^2$, we have $V\cong H_{n-1,t}$.
If $V=0$, the eigenvalues $x^{20}$ and $x^{14}$ are both absent,
the latter since $t\notin\Sigma_{n-2}$. In this case the assertion
follows from Lemma~\ref{lem:F4-BMW-factorization}.
Suppose that $V\ne0$.

The braid $\sigma_2\sigma_1^2\sigma_2$ acts on the first
three factors as the monodromy of $Z^2$ and $Z$.
By naturality,
\[
 (\sigma_2\sigma_1^2\sigma_2)(u\otimes1_Z)
 =(u\otimes1_Z)c_{Z,Z}^2,
\]
where $u:Z\to Z^2$ is the inclusion of the generator
summand. Thus it preserves $V$ and acts on it as
$\sigma_1^2$ on $H_{n-1,t}$. Similarly, the operators $\sigma_3,\ldots,\sigma_{n-1}$
on $V$ correspond to $\sigma_2,\ldots,\sigma_{n-2}$
on $H_{n-1,t}$.

Since $Z\subset Z^2$ by Lemma~\ref{lem:F4-generator-powers},
we have $\Sigma_{n-3}\subseteq\Sigma_{n-2}$.
Thus $t\notin\Sigma_{n-3}$, and
$\operatorname{Hom}(Z_t,Z^{n-3})=0$.
By iterating~\eqref{eq:braid-restriction}, it follows that
the eigenvalue $x^{14}$ corresponding to the unit summand
of $Z^2$ does not occur on $H_{n-1,t}$.
By Lemma~\ref{lem:F4-braiding-eigenvalues}, the squares
of the remaining braiding eigenvalues are pairwise distinct.
Hence $\sigma_1$ on $H_{n-1,t}$ is a polynomial in
$\sigma_1^2$. By the hypothesis
$A_{n-1}^{\mathrm{br}}=A_{n-1}$, the operators
$\sigma_1^2,\sigma_2,\ldots,\sigma_{n-2}$ therefore
generate $\operatorname{End}(H_{n-1,t})$.
The corresponding operators on $V$ generate
$\operatorname{End}(V)$.

Suppose that $W\subset H_{n,t}$ is a nonzero proper
$B_n$-submodule. Since $W\cap V$ is invariant under
the above operators, either $W\cap V=0$ or $V\subseteq W$.
Since $\sigma_1$ is diagonalizable, either $W$ or $H_{n,t}/W$
has no eigenvalue $x^{20}$ of $\sigma_1$.
Moreover, since $t\notin\Sigma_{n-2}$, the eigenvalue
$x^{14}$ does not occur on $H_{n,t}$.
Consequently, by Lemma~\ref{lem:F4-braiding-eigenvalues},
the spectrum of $\sigma_1$ on one of these two modules
is contained in $\{x,-1,x^{10}\}$.
By Lemma~\ref{lem:F4-BMW-factorization}, the normalized
braid action on this module factors through $D_n(q,q^{-19})$.
Taking an irreducible subquotient completes the proof.
\end{proof}

The BMW algebras are cellular in the sense of Graham
and Lehrer~\cite{GL96}, by a result of Xi~\cite{Xi00}.
Their cell modules are indexed by partitions $\lambda$
of $n-2f$, where $0\leq f\leq\lfloor n/2\rfloor$.
We regard the right cell modules of Rui and Si as left modules
via the anti-involution fixing each $g_i$~\cite[Lemma~2.2(b)]{RS09}.
By Enyang's construction (see~\cite[Theorem~2.16]{RS09}),
these modules have bases indexed by sequences of partitions
$\varnothing=\lambda_0,\lambda_1,\ldots,\lambda_n=\lambda$,
where each partition is obtained from the preceding one
by adding or removing a box.
When $D_n(q,r)$ is semisimple, its cell modules form
a complete set of pairwise nonisomorphic simple modules.

The full twist in the generators $\sigma_i=qg_i$ acts on the
cell module indexed by $\lambda$ by the scalar
\[
 q^{n(n-1)}r^{-2f}q^{2\sum_{(i,j)\in\lambda}(j-i)}.
\]
Indeed, the product of the Jucys--Murphy elements
$L_1=r$, $L_{i+1}=g_iL_i g_i$ is $r^n$ times the full twist
in the $g_i$. For generic parameters this central element acts
by a scalar, obtained by multiplying the diagonal entries
in~\cite[Theorem~2.19]{RS09}. Each added box contributes
$rq^{2(j-i)}$ and its removal contributes the inverse.
This gives the displayed formula, which specializes in the free
cell basis of~\cite[Theorem~2.16]{RS09} even when the specialized
algebra is not semisimple.
For our parameters this scalar is
$x^{\binom n2+19f+\sum_{(i,j)\in\lambda}(j-i)}$.

\begin{lemma}\label{lem:F4-four}
We have $A_4^{\mathrm{br}}(Z)=A_4(Z)$ for $Z=X,Y$.
For each $t\in\Sigma_4\setminus\Sigma_3$, the normalized
braid actions on $H^X_{4,t}$ and $H^Y_{4,t}$ factor through
$D_4(q,q^{-19})$ and give isomorphic simple modules.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:braid-propagation}, it suffices
to establish irreducibility and pairwise nonisomorphism
of the modules $H_{4,t}$ for $t\in\Sigma_4\setminus\Sigma_2$.
The latter follows from their distinct full-twist scalars
$x^{h_t-48}$, by Table~\ref{tab:F4-simple-labels}.

By~\cite[Theorem~5.9]{RS09}, the algebra $D_4(q,q^{-19})$
is semisimple. 
Table~\ref{tab:F4-BMW-four} gives the dimensions of the simple
$D_4(q,q^{-19})$-modules and their full-twist exponents $a$ modulo $26$.
The last column gives the indices $t\in\Sigma_4\setminus\Sigma_2$
for which the full twist on $H_{4,t}$ acts by $x^a$.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Simple modules of $D_4(q,q^{-19})$}
\label{tab:F4-BMW-four}
\smallskip
\begin{tabular}{@{}crcc@{}}
Partition $\lambda$ & Dimension
 & Full-twist exponent $a$
 & $t\in\Sigma_4\setminus\Sigma_2$ \\ \hline
$(4)$         & $1$ & $12$ & $4$\\
$(3,1)$       & $3$ & $8$  & $7$\\
$(2,2)$       & $2$ & $6$  & $8$\\
$(2,1,1)$     & $3$ & $4$  & $10$\\
$(1^4)$       & $1$ & $0$  & $13$\\
$(2)$         & $6$ & $0$  & $13$\\
$(1,1)$       & $6$ & $24$ & $14$\\
$\varnothing$ & $3$ & $18$ & $15$
\end{tabular}
\end{minipage}
\end{center}

For $t\in\Sigma_3\setminus\Sigma_2=\{3,6,9,12\}$,
the full-twist exponents are $20,17,14,10$, respectively.
None occurs in Table~\ref{tab:F4-BMW-four}, so
Lemma~\ref{lem:F4-BMW-subquotient} gives irreducibility
of these four modules.

For $t\in\Sigma_4\setminus\Sigma_3$, neither of the braiding
eigenvalues $x^{14}$ and $x^{20}$ corresponding to the summands
$\mathbf1$ and $Z$ of $Z^2$ occurs on $H_{4,t}$.
By Lemma~\ref{lem:F4-BMW-factorization}, its normalized
braid action factors through $D_4(q,q^{-19})$.
Its full-twist scalar $x^{h_t-48}$ and dimension $m_4(t)$
(Tables~\ref{tab:F4-simple-labels} and~\ref{tab:F4-generator-fusion},
respectively) identify it with the corresponding simple BMW module in
Table~\ref{tab:F4-BMW-four}, except possibly for $t=13$.

The simple module indexed by $(1^4)$ restricts
to $H_{3,9}$ on $B_3$. 
But $M_{9,13}=0$ by Table~\ref{tab:F4-generator-fusion},
so it cannot occur in $H_{4,13}$ by
Lemma~\ref{lem:braid-restriction}.
 Thus $H_{4,13}$
is the simple BMW module indexed by $(2)$.
\end{proof}

\begin{lemma}\label{lem:F4-five}
We have $A_5^{\mathrm{br}}(Z)=A_5(Z)$ for $Z=X,Y$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:F4-four} and
Proposition~\ref{prop:braid-propagation}, it suffices
to prove irreducibility of the modules $H_{5,t}$ for
$t\in\Sigma_5\setminus\Sigma_3$, since their full-twist
scalars $x^{h_t-60}$ are pairwise distinct.

Suppose that one of these modules is reducible.
By Lemma~\ref{lem:F4-BMW-subquotient}, it has an irreducible
subquotient $U$ whose normalized braid action factors
through $D_5(q,q^{-19})$.

By Lemma~\ref{lem:F4-four}, restriction to $B_4$ factors through
the semisimple algebra $A_4$. Thus, by~\eqref{eq:braid-restriction},
$U|_{B_4}$ is a direct sum of modules $H_{4,v}$ with $M_{vt}>0$.
The $x^{20}$-eigenspace of $\sigma_1$ on $H_{4,v}$ is isomorphic
to $H_{3,v}$. Since this eigenvalue does not occur on $U$,
we must have $v\notin\Sigma_3$.
These modules were identified with simple
$D_4(q,q^{-19})$-modules in Lemma~\ref{lem:F4-four}.
In particular, the simple module indexed by $(1^4)$
cannot occur in the restriction of $U$.

Every simple module of a cellular algebra is a quotient
of a cell module and occurs in the corresponding cell
module with multiplicity $1$
\cite[Theorem~3.4 and Proposition~3.6]{GL96}.
Consequently, a cell module whose full-twist scalar
differs from those of all other cell modules is simple.

By~\cite[Theorem~2.16]{RS09}, the restriction of a cell
module indexed by $\lambda$ to $D_4(q,q^{-19})$ has a
filtration with successive quotients indexed by partitions
obtained from $\lambda$ by adding or removing a box.
Since $D_4(q,q^{-19})$ is semisimple, this filtration splits.
The third column of the following table gives the indices
$t\in\Sigma_5\setminus\Sigma_3$ for which
$h_t-60\equiv a\pmod{26}$, using
Table~\ref{tab:F4-simple-labels}.
\[
\begin{array}{cccl}
\text{Partition }\lambda &
\text{Full-twist exponent }a &
t\in\Sigma_5\setminus\Sigma_3 &
\text{Constituents on restriction}\\ \hline
(5)       &20&8 &(4)\\
(4,1)     &15&- &(4),(3,1)\\
(3,2)     &12&14&(3,1),(2,2)\\
(3,1,1)   &10&- &(3,1),(2,1,1)\\
(2,2,1)   & 8&- &(2,2),(2,1,1)\\
(2,1^3)   & 5&- &(2,1,1),(1^4)\\
(1^5)     & 0&4 &(1^4)\\
(3)       & 6&15&(4),(3,1),(2)\\
(2,1)     & 3&- &(3,1),(2,2),(2,1,1),(2),(1,1)\\
(1^3)     & 0&4 &(2,1,1),(1^4),(1,1)\\
(1)       &22&7 &(2),(1,1),\varnothing
\end{array}
\]
For $t\in\Sigma_5\setminus\Sigma_3$, we distinguish three
cases according to the number of cell modules having
the same full-twist scalar as $H_{5,t}$.

For $t=10,13$, there is no cell module with the required
full-twist scalar.

For $t=7,8,14,15$, there is exactly one such cell module,
and it is simple. By Table~\ref{tab:F4-BMW-four}, the
restrictions of these modules to $B_4$ contain
$H_{4,14}$, $H_{4,4}$, $H_{4,7}$, and $H_{4,13}$,
respectively. But Table~\ref{tab:F4-generator-fusion} gives
\[
 M_{14,7}=M_{4,8}=M_{7,14}=M_{13,15}=0.
\]
Thus none of these modules can occur as $U$.

It remains to consider $t=4$, for which two cell modules,
indexed by $(1^5)$ and $(1^3)$, have the required
full-twist scalar. Table~\ref{tab:F4-generator-fusion}
gives $M_{v4}>0$ for $v\in\Sigma_4\setminus\Sigma_3$
only when $v=4,7$. By Table~\ref{tab:F4-BMW-four},
neither of the two cell modules contains $H_{4,4}$
or $H_{4,7}$ upon restriction to $B_4$.
Hence neither can have $U$ as a quotient.

We have thus excluded the existence of $U$ in all cases,
proving irreducibility of $H_{5,t}$ for every
$t\in\Sigma_5\setminus\Sigma_3$.
\end{proof}

\begin{proposition}\label{prop:F4-generation}
The objects $X$ and $Y$ are braid-generating.
\end{proposition}

\begin{proof}
Braid generation in degrees $2$ and $3$ was established
above, and Lemmas~\ref{lem:F4-four} and~\ref{lem:F4-five}
give braid generation in degrees $4$ and $5$.
Since $\Sigma_6=\Sigma_4$ by
Lemma~\ref{lem:F4-generator-powers},
the assertion follows from
Corollary~\ref{cor:finite-braid-generation}.
\end{proof}

\subsection{Comparison of the transfer operators}
\label{subsect:F4-lower comparison}

By Theorem~\ref{thm:generator-one-step-extension}, the extension
of $\phi_3$ through degree $4$ involves the comparison of the
new parts in degree $4$ and of the transfer operators in degree $3$.
Lemma~\ref{lem:F4-four} gives the former.

Recall that $b_Z:\mathbf1\to Z^2$ and $v_Z:Z^2\to\mathbf1$ are the maps
of \S\ref{subsect:two-sided-towers}, while $u:Z\to Z^2$ and $v:Z^2\to Z$
are as in \S\ref{subsect:generator-propagation}.
The rigidity isomorphism~\eqref{eq:basic-construction-rigidity} is
\[
 \beta_n:A_n\xrightarrow{\sim}
 \operatorname{Hom}(Z^{n-1},Z^{n+1}),\quad
 \beta_n(a)=R(a)(1_{Z^{n-1}}\otimes b_Z).
\]
Transporting the action of $\sigma_n$ by postcomposition
through $\beta_n$, we obtain a linear operator
$G_n:A_n\to A_n$ given by
\[
 G_n(a)=\beta_n^{-1}(\sigma_n\beta_n(a)).
\]

\begin{lemma}\label{lem:F4-transfer-polynomial}
There is a polynomial $f\in\mathbb C[z]$ of degree at most $4$,
independent of $n$ and of the choice of $Z=X,Y$, such that
$T_n=f(G_n)$ for every $n\geq2$.
\end{lemma}

\begin{proof}
By rigidity, there is a morphism $w:Z\to Z^2$ satisfying
$(u\otimes1_Z)b_Z=(1_Z\otimes w)b_Z$.
By the definition of $T_n$, we have
\[
\begin{aligned}
 \beta_n(T_n(a))
 &=(K_n\otimes1_Z)(a\otimes1_{Z^2})
 (J_n\otimes1_Z)(1_{Z^{n-1}}\otimes b_Z)\\
 &=(1_{Z^{n-1}}\otimes v\otimes1_Z)
 (1_{Z^n}\otimes w)\beta_n(a)\\
 &=(1_{Z^{n-1}}\otimes
 ((v\otimes1_Z)(1_Z\otimes w)))\beta_n(a).
\end{aligned}
\]
Since $A_2$ is generated by $c_{Z,Z}$ and has dimension $5$,
we have $(v\otimes1_Z)(1_Z\otimes w)=f(c_{Z,Z})$
for some polynomial $f$ of degree at most $4$.
Thus, by the definition of $G_n$,
\[
\beta_n(T_n(a))=f(\sigma_n)\beta_n(a)
=\beta_n(f(G_n)(a)).
\]
Hence $T_n=f(G_n)$.

It remains to show that the polynomial is independent
of the choice of $Z$. For $n=2$ the rigidity isomorphism
takes the form $\beta_2:A_2\to H_{3,1}$.
The vector $\beta_2(1)=1_Z\otimes b_Z$ spans the
$x^{14}$-eigenspace of $\sigma_2$.
We may therefore normalize the isomorphism of $B_3$-modules
$H^X_{3,1}\cong H^Y_{3,1}$ from
Proposition~\ref{prop:F4-three} so that it identifies
these vectors. Since $\beta_2(a)=R(a)\beta_2(1)$,
it follows that $\phi_2G_2^X=G_2^Y\phi_2$.

On the other hand, Lemma~\ref{lem:generator-corner-compatibility}
and~\eqref{eq:generator-compression} give
$\phi_2T_2^X=T_2^Y\phi_2$.
Since $G_2$ has $5$ distinct eigenvalues, the polynomial
of degree at most $4$ satisfying $T_2=f(G_2)$ is unique.
Thus the same polynomial works for $X$ and $Y$.
\end{proof}

For the next lemma we work with $X$ in the unitary category
$\mathcal C$, writing $A_n=A_n(X)$ and $H_{n,t}=H^X_{n,t}$.
For $i\in\Sigma_2$, let $P_i$ and $Q_i$ be the spectral
idempotents of $\sigma_1$ and $\sigma_2$, respectively,
corresponding to the eigenvalue $x^{\epsilon_i}$.
Recall the sets $I_t$ in the proof of
Proposition~\ref{prop:F4-three}.

Since the irreducible modules $H_{3,t}$ have dimension
at most $5$ by Lemma~\ref{lem:F4-generator-powers},
we may apply~\cite[Proposition~2.2]{TW}.
It follows that the projection of a nonzero
$\sigma_1$-eigenvector with eigenvalue $x^{\epsilon_i}$
onto a $\sigma_2$-eigenline with eigenvalue $x^{\epsilon_k}$
is nonzero whenever $k\ne i$.
Since the nonzero spectral idempotents on $H_{3,t}$
are orthogonal projections of rank $1$, we obtain
\begin{equation}\label{eq:F4-spectral-nonvanishing}
 P_iQ_kP_j|_{H_{3,t}}\ne0
 \quad\text{for }i,j,k\in I_t,\quad k\notin\{i,j\}.
\end{equation}

Another useful consequence of~\cite[Lemma~2.3(a)]{TW}
is that if $E$ is the sum of two $\sigma_1$-eigenlines
in a $4$-dimensional irreducible $B_3$-module, then
$E\cap\Delta E=0$, where $\Delta=\sigma_1\sigma_2\sigma_1$.
Since $\sigma_1E=E$, this implies
\begin{equation}\label{eq:F4-transversality}
 E\cap\sigma_2E=0.
\end{equation}

\begin{lemma}\label{lem:F4-three-span}
Put $W=R(A_2)L(A_2)R(A_2)$, where products denote
linear spans. Then $A_3=W+\sigma_2W$.
\end{lemma}

\begin{proof}
Equip $A_3$
with the Hilbert--Schmidt inner product on the direct
sum of its simple matrix algebras.
By Lemma~\ref{lem:algebraic-basic-construction},
$R(A_2)Q_0R(A_2)$ is the matrix ideal
$\operatorname{End}(H_{3,1})$ of $A_3$.
In particular, this ideal is contained in $W$.

We claim that
\begin{equation}\label{eq:F4-three-complement}
 W^\perp\subseteq(P_2+P_5)A_3(P_2+P_5).
\end{equation}
Since $\sigma_1$ has simple spectrum on each $H_{3,t}$,
the space $P_iA_3P_j$ is a direct sum of $1$-dimensional
spaces indexed by those $t$ for which $i,j\in I_t$.
Using the sets $I_t$ and
\eqref{eq:F4-spectral-nonvanishing}, we can successively
isolate these spaces by elements of $W$, as indicated
in the following table.
The second column lists the indices $t$ in the order
in which the corresponding spaces are obtained,
and the third column gives the elements $a$ used
in the products $P_i a P_j$.
The contribution of $\operatorname{End}(H_{3,1})$,
already contained in $W$, is omitted.
\[
\begin{array}{ccl}
(i,j)&\text{Indices }t& a\\ \hline
(1,11)&5&Q_2\\
(11,11)&5,12&Q_1,Q_2\\
(11,2)&5,12&Q_1,Q_5\\
(11,5)&5,12&Q_1,Q_2\\
(1,1)&5,2,11,0&Q_{11},Q_2,Q_5,1\\
(1,2)&5,2&Q_{11},Q_5\\
(1,5)&5,2,11&Q_{11},Q_2,\sigma_2
\end{array}
\]
In the last row, $P_1\sigma_2P_5$ is nonzero on
$H_{3,11}$ by irreducibility of this $2$-dimensional
module.
Interchanging $i$ and $j$ amounts to taking adjoints.
Thus $P_iA_3P_j\subseteq W$ whenever at least one of
$i,j$ is outside $\{2,5\}$, proving
\eqref{eq:F4-three-complement}.

Since left multiplication by $\sigma_2$ is unitary,
\[
 (W+\sigma_2W)^\perp=W^\perp\cap\sigma_2W^\perp.
\]
Let $z$ belong to this intersection and write $z_t$
for its component in $\operatorname{End}(H_{3,t})$.
By~\eqref{eq:F4-three-complement}, the image of $z_t$
is contained in $E_t\cap\sigma_2E_t$, where
$E_t=(P_2+P_5)H_{3,t}$.

Applying~\eqref{eq:F4-transversality} to $H_{3,5}$
gives $z_5=0$. Similarly, $z_{11}=0$ since $E_{11}$
is an eigenline of $\sigma_1$ and $H_{3,11}$
is irreducible. Also, $z_1=0$ since
$\operatorname{End}(H_{3,1})\subseteq W$.

For $i,j\in\{2,5\}$, orthogonality of $z$ to
$P_iQ_1P_j$ and~\eqref{eq:F4-spectral-nonvanishing}
now give $z_2=0$.
Similarly, orthogonality to $P_iQ_{11}P_j$
gives $z_{12}=0$.

Thus only the components of $z$ in the matrix ideals
corresponding to $H_{3,3}$, $H_{3,6}$ and $H_{3,9}$
can be nonzero. On the direct sum of these modules
the braid generators satisfy the quadratic Hecke
relation $(\sigma_i-x)(\sigma_i+1)=0$.
The image of the braid group algebra is therefore
spanned by the images of
\[
 1,\ \sigma_1,\ \sigma_2,\ \sigma_1\sigma_2,\
 \sigma_2\sigma_1,\ \sigma_1\sigma_2\sigma_1,
\]
all of which belong to $W$.
By Proposition~\ref{prop:F4-three} and the Jacobson
density theorem, this image is the direct sum of
the three corresponding matrix algebras.
Since $z\perp W$, we conclude that $z=0$.
\end{proof}

\begin{lemma}\label{lem:F4-transfer-comparison}
We have $\phi_3G_3^X=G_3^Y\phi_3$ and
$\phi_3T_3^X=T_3^Y\phi_3$.
\end{lemma}

\begin{proof}
Identify $A_3(X)$ and $A_3(Y)$ via $\phi_3$ and denote
the common algebra by $A$. Write $G,G'$ for the respective
operators $G_3$ and put $D=G-G'$.
Let $B$ denote left multiplication by $\sigma_2$ and
$W=R(A_2)L(A_2)R(A_2)$.

For $a\in A_n$ and $b,c\in A_{n-1}$ we have
$\beta_n(R(b)aR(c))=R^2(b)\beta_n(a)c$.
Since $R^2(b)$ commutes with $\sigma_n$, the operator $G_n$
is an $R(A_{n-1})$-bimodule map. Similarly,
$\beta_n(L(b))=1_Z\otimes\beta_{n-1}(b)$ gives
$G_nL=LG_{n-1}$ for $n\geq2$. In particular, for
$a,b,c\in A_2$,
\[
 G_3(R(a)L(b)R(c))=R(a)L(G_2(b))R(c).
\]
Since $\phi_2G_2^X=G_2^Y\phi_2$ by the proof of
Lemma~\ref{lem:F4-transfer-polynomial}, the operators
$G$ and $G'$ preserve $W$ and agree on it.

We claim that $D(A)$ is a left ideal of $A$.
By Lemma~\ref{lem:F4-three-span} applied to $X$,
$A=W+BW$, so $D(A)=D(BW)$.
Under $\beta_3$, the operator $B$ corresponds to postcomposition
by $\sigma_2$. Hence the braid relation gives
$BGB=GBG$ and $BG'B=G'BG'$. For $w\in W$ we obtain
\[
 BD(Bw)=GBGw-G'BG'w=D(BGw),
\]
since $Gw=G'w$. Thus $D(A)$ is stable under left multiplication
by $\sigma_2$ and, by the bimodule property, by $R(A_2)$.
These generate $A$ by Proposition~\ref{prop:F4-three}, proving
the claim.

The categorical traces on $A_3(X)$ and $A_3(Y)$ agree under
$\phi_3$, since on each matrix block the trace is the ordinary
matrix trace multiplied by the dimension of the corresponding
simple object. Denote this common trace by $\operatorname{tr}$.
For $Z=X,Y$, the contraction~\eqref{eq:finite-contraction} satisfies
\[
 E_3(G_3(a))=(1_{Z^2}\otimes v_Z)\sigma_3\beta_3(a)
 =x^{14}E_3(a),
\]
since $v_Zc_{Z,Z}=x^{14}v_Z$.
The right evaluation corresponding to $b_Z$ in the ribbon
structure is $(\dim Z)v_Z$, as its composite with $b_Z$
is $\dim Z$ and $\dim\operatorname{Hom}(Z^2,\mathbf1)=1$.
Closing the remaining strands therefore gives
$\operatorname{tr}(G_3(a))=x^{14}\operatorname{tr}(a)$
on both sides.

Thus $\operatorname{tr}$ vanishes on the left ideal $D(A)$.
In particular $\operatorname{tr}(bD(a))=0$ for all $a,b\in A$.
Since all the simple dimensions are nonzero, the trace pairing
is nondegenerate. Hence $D=0$.

The equality $\phi_3T_3^X=T_3^Y\phi_3$ now follows
from Lemma~\ref{lem:F4-transfer-polynomial}.
\end{proof}

\subsection{Spanning and reconstruction}
\label{subsect:F4-bimodule-spanning}

For the two spanning lemmas below we work with $X$.
We use the notation of Lemma~\ref{lem:F4-three-span} and take
the inner products on $H_{3,t}$ to be linear in the second variable.

\begin{lemma}\label{lem:F4-local-generator-span}
Generator-ideal spanning holds for $X$ in degree $3$.
\end{lemma}

\begin{proof}
We have $e_2=Q_1$, the spectral projection of $\sigma_2$
corresponding to $x^{20}$.
By~\eqref{eq:F4-spectral-nonvanishing}, we have
$P_iQ_1|_{H_{3,t}}\ne0$ for $t\in\Sigma_2$ and
$i\in I_t\setminus\{1\}$.
We claim that this also holds for $i=1$.
For $t=0$ this is immediate.

Suppose that $t\in\Sigma_2\setminus\{0\}$ and
$Q_1\xi=0$ for a nonzero vector $\xi\in P_1H_{3,t}$.
Since $\Delta$ conjugates $\sigma_1$ to $\sigma_2$,
we have $\Delta\xi\in Q_1H_{3,t}$ and hence
$\langle\xi,\Delta\xi\rangle=0$.
As $\Delta=\sigma_1\sigma_2\sigma_1$, it follows that
$\langle\xi,\sigma_2\xi\rangle=0$.
On the other hand,
\[
 \operatorname{Im}(x^{-1}\langle\xi,\sigma_2\xi\rangle)
 =\sum_{k\ne1}\operatorname{Im}(x^{\epsilon_k-1})
 \|Q_k\xi\|^2>0.
\]
Indeed, all the coefficients in this sum are nonnegative,
and the coefficient for $k=5$ is positive.
Moreover, $5\in I_t$ and $Q_5\xi\ne0$
by~\eqref{eq:F4-spectral-nonvanishing}.
This contradiction proves the claim.

Let $z_t$ be the central idempotent of $A_3$ corresponding
to $t\in\Sigma_2$. Since $Q_1$ is an orthogonal projection of
rank $1$ on $H_{3,t}$, the elements $P_i(z_tQ_1)P_j$, $i,j\in I_t$,
are nonzero scalar multiples of the matrix units in this block.
Now $z_tQ_1\in e_2A_3e_2=\iota_2(A_2)$ and these blocks constitute
the generator ideal. Thus $A_3e_2A_3=R(A_2)\iota_2(A_2)R(A_2)$,
as required.
\end{proof}

\begin{lemma}\label{lem:F4-new-part-span}
Spanning of the new part holds for $X$ in degrees $3$ and $4$.
\end{lemma}

\begin{proof}
Let $n=3,4$. The generator ideal $A_ne_{n-1}A_n$ consists of
the blocks indexed by $\Sigma_{n-1}$. Since
$\Sigma_{n-2}\subseteq\Sigma_{n-1}$, it contains both
$p_{n-1}$ and $e_{n-1}$, the spectral idempotents of
$\sigma_{n-1}$ for $x^{14}$ and $x^{20}$, respectively.
Thus on each simple module of $\overline A_n$ the spectrum of
every elementary braid operator is contained in $\{x,-1,x^{10}\}$.
By Lemma~\ref{lem:F4-BMW-factorization} and
Proposition~\ref{prop:F4-generation}, $\overline A_n$ is
a quotient of $D_n(q,q^{-19})$.

The image of the BMW algebra on the first $n-1$ strands is
$\overline R(\overline A_{n-1})$ by braid generation.
Since the images of $1,g_{n-1},\mathsf{E}_{n-1}$ belong to
$\overline L(\overline A_{n-1})$, the BMW spanning identity
\cite[Theorem~7.3(d)]{TWBCD} gives~\eqref{eq:new-part-span}.
\end{proof}

\begin{theorem}[Recognition]\label{thm:F4-recognition}
Let $\mathcal D$ be a modular fusion category over $\mathbb C$.
Any bijection between the simple classes of $\mathcal C(F_4,4)$
and $\mathcal D$ preserving the unit, the normalized $S$-matrix
and the twists is induced by a braided equivalence
$\mathcal C(F_4,4)\to\mathcal D$, unique up to monoidal natural
isomorphism.
\end{theorem}

\begin{proof}
Write $X_i\mapsto Y_i$ for the given bijection and put
$X=X_1$, $Y=Y_1$ as in \S\ref{subsect: F4 generator}.
We apply Theorem~\ref{thm:generator-one-step-extension} with
$m=3$ to the labelled tower isomorphism of
Proposition~\ref{prop:F4-three}.
The towers are generated in degree two by
Proposition~\ref{prop:F4-generation}, and the two spanning
hypotheses hold by Lemmas~\ref{lem:F4-local-generator-span}
and~\ref{lem:F4-new-part-span}.

Condition~(i) is Lemma~\ref{lem:F4-transfer-comparison}.
For~(ii), the blocks of the new parts in degree $4$ are
indexed by $\Sigma_4\setminus\Sigma_3$.
By Lemma~\ref{lem:F4-four}, for every such $t$ there is a
$B_4$-module isomorphism $H^X_{4,t}\cong H^Y_{4,t}$.
Conjugation by these isomorphisms gives an isomorphism
$\overline A_4(X)\to\overline A_4(Y)$ respecting both shifts
from degree $3$, since the shifts take the braid generators
to the corresponding generators on the first and last three
strands. Thus the labelled isomorphism extends through degree
$4$ with the prescribed correspondence of simple classes.

By Proposition~\ref{prop:generator-spans-propagate}(i),
generator-ideal spanning holds for $X$ in degree $4$.
Part~(ii) of the same proposition and
Lemma~\ref{lem:F4-new-part-span} give algebra spanning in
degree $4$. Thus $X$ has the bimodule spanning property in
that degree. In view of Lemma~\ref{lem:F4-generator-powers}
and Proposition~\ref{prop:F4-generation}, we can now apply
Corollary~\ref{cor:finite-braided-equivalence} with $m=4$.
This proves existence and uniqueness.
\end{proof}

\subsection{Consequences}
\label{subsect: reversal equivalence}

Let $\mathcal B$ be the braided fusion category over
$\mathbb Q(\zeta_{13})$ defined by the $F$- and $R$-matrices
of Morrison~\cite[Theorem~4.1]{Morrison26}.
Write $\mathcal B_{\mathbb C}$ for its extension of scalars
under the embedding $\zeta_{13}\mapsto\exp(2\pi i/13)$.

\begin{corollary}\label{cor:F4-Morrison}
There is a braided equivalence
$\mathcal C(F_4,4)\to\mathcal B_{\mathbb C}$ preserving the
highest weight labels, unique up to monoidal natural isomorphism.
\end{corollary}

\begin{proof}
By~\cite[Proposition~4.5]{Morrison26}, the spherical structure
of positive dimensions makes $\mathcal B_{\mathbb C}$ a modular
fusion category with the same $S$-matrix and twists as
$\mathcal C(F_4,4)$ in the highest weight labelling.
The assertion follows from Theorem~\ref{thm:F4-recognition}.
\end{proof}

In particular, $\mathcal B_{\mathbb C}$ admits a unitary structure
by transport along this equivalence.
Morrison~\cite[Theorem~5.2(ii)--(iv)]{Morrison26} also established
braid reversal and triviality of the group of braided autoequivalences
for $\mathcal B_{\mathbb C}$. In the notation of
\S\ref{subsect: F4 modular data}, the permutation denoted by $\pi$
in~\cite{Morrison26} is $\gamma$, whose square is our $\pi$.

We return to the algebraically closed field $\Bbbk$ of
characteristic $0$ and the choice of $q$ in
Section~\ref{sect: F4 category}.

\begin{corollary}\label{cor:F4-braiding-reversal}
There is a braided equivalence
$F:\mathcal C(F_4,4)\to\mathcal C(F_4,4)^{\mathrm{rev}}$
taking $X_{\omega_4}$ to $X_{2\omega_1}$ and inducing the permutation
$\pi$ of Proposition~\ref{prop:F4-modular-symmetry} on simple classes.
\end{corollary}

\begin{proof}
Over $\mathbb C$ take $\mathcal D=\mathcal C^{\mathrm{rev}}$
and $Y_i=X_{\pi(i)}$, so $Y=Y_1=X_{15}=X_{2\omega_1}$. The reverse braiding inverts the twists
and conjugates the normalized $S$-matrix, which is real.
Thus Proposition~\ref{prop:F4-modular-symmetry} and
Theorem~\ref{thm:F4-recognition} give the desired equivalence.

For the assertion over $\Bbbk$, we descend the finite tower
comparison to $\Bbbk_0$. Since extension of scalars from
$\Bbbk_0$ to $\mathbb C$ is exact and faithful, braid generation
in degrees $2$ through $5$ and equality of the kernels of the
two braid actions through degree $4$ descend to $\Bbbk_0$.
The common quotients of $\Bbbk_0[B_n]$, $2\leq n\leq4$, give
the isomorphism of two-sided towers over $\Bbbk_0$.
It preserves the prescribed labels, since the corresponding
central block idempotents are defined over $\Bbbk_0$ and are
identified after extension to $\mathbb C$.
The spanning identities~\eqref{eq:generator-algebra-span}
and~\eqref{eq:generator-ideal-span} for $X$ in degree $4$
also descend, since both sides are defined over $\Bbbk_0$.
Extending scalars to $\Bbbk$ and applying
Corollary~\ref{cor:finite-braided-equivalence} with $m=4$,
we obtain the desired equivalence.
\end{proof}

This realizes the symmetry predicted in~\cite[Remark~6.105]{MST}.

\begin{corollary}
The group of braided autoequivalences of $\mathcal C(F_4,4)$
is trivial. The braid-reversing equivalence $F$ of
Corollary~\ref{cor:F4-braiding-reversal} is unique up to
monoidal natural isomorphism. Moreover, there is a unique
monoidal natural isomorphism $\alpha:F^2\to\operatorname{Id}_{\mathcal C}$
and it satisfies $\alpha F=F\alpha$.
\end{corollary}

\begin{proof}
Any monoidal natural automorphism of
$\operatorname{Id}_{\mathcal C}$ acts on $X$ by a scalar
$\lambda\ne0$. Since $X\subset X^2$, naturality and
monoidality imply $\lambda=\lambda^2$, so $\lambda=1$.
As $X$ generates $\mathcal C$, this automorphism is trivial.

It follows that the twist is unique, so every braided
autoequivalence preserves it. The calculation of the twist
exponents in Proposition~\ref{prop:F4-modular-symmetry} applies
over $\Bbbk$ and shows that every such autoequivalence fixes
the simple classes. Since $X$ is braid-generating and
$\langle X^2\rangle=\mathcal C$, it follows from
Corollary~\ref{cor:braided-autoequivalence-fixing-generator}
that every braided autoequivalence is monoidally
naturally isomorphic to the identity.

The composite of a braid-reversing equivalence with
a quasi-inverse of another is braided, proving
uniqueness. Similarly, $F^2$ is braided, so there is
a monoidal natural isomorphism
$\alpha:F^2\to\operatorname{Id}_{\mathcal C}$.
By the first paragraph, $\alpha$ is unique. The two monoidal
natural isomorphisms $\alpha F,F\alpha:F^3\to F$
must coincide as well.
\end{proof}

Thus $F$ defines an action of $\mathbb Z/2\mathbb Z$
on the underlying fusion category $\mathcal C$, with
the nontrivial element reversing the braiding.

\begin{corollary}
The class of $\mathcal C(F_4,4)$ in the Witt group
of non-degenerate braided fusion categories has order $2$.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:F4-braiding-reversal},
$[\mathcal C(F_4,4)]=-[\mathcal C(F_4,4)]$.
Over $\mathbb C$, $\mathcal C(F_4,4)$ admits no exceptional
connected \'etale algebras by~\cite[Table~1.1]{Gannon23}.
By Table~\ref{tab:F4-generator-fusion}, $X\otimes X_i$ is simple
only for $i=0$, so there are no nontrivial invertible objects.
Thus $\mathcal C(F_4,4)$ is completely anisotropic over $\mathbb C$.

The same holds over $\Bbbk$. Indeed, the multiplication and
unit of a connected \'etale algebra over $\Bbbk$, together with
a bimodule splitting of its multiplication, are defined over a
finitely generated extension of $\Bbbk_0$. Embedding this field
in $\mathbb C$ compatibly with the embedding fixed in
Section~\ref{sect: F4 category} gives a connected \'etale algebra
with the same simple multiplicities.
Hence the Witt class of $\mathcal C(F_4,4)$ is nontrivial
by~\cite[Theorem~5.13]{DMNO}.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}